\documentclass[12pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=5.65in,textheight=8.3in,headheight=16pt,centering]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,microtype,xcolor}
\definecolor{ink}{RGB}{14,65,88}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={David Ganz},pdftitle={Universal tensor catalysis and exact catalyst spectra},pdfsubject={Tensor restriction, finite-dimensional representations and arithmetic}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{ex}[thm]{Example}
\newtheorem{remark}[thm]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\spec}{\mathcal D}
\newcommand{\Cat}{\mathcal C}

\newcommand{\bQ}{\overline{\mathbb Q}}
\newcommand{\alg}{\overline{\mathbb Z}}
\newcommand{\bo}{\boxtimes}
\newcommand{\bt}{\mathop{\boxtimes}}
\newcommand{\cp}{\rightsquigarrow}
\newcommand{\hh}[1]{\href{https://hexagonmath.org/pdf/#1}{Hexagon #1}}
\title{\vspace{-1.5em}\bfseries Universal tensor catalysis and exact catalyst spectra}
\author{David Ganz}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
An exact catalyst is a nonzero tensor borrowed for a restriction and returned entry by entry. We construct tensor pencils for which the minimum nonzero matrix rank in the slice space of any successful catalyst is itself a sufficient identity size. At each size, conversion of two lists of factors is equivalent to perfect matching by solutions of prescribed noncommutative equations in that matrix size. This holds over every B\'ezout domain, with no bound on the catalyst or the length of the lists. Applications include exact additive spectra, least common multiples of borrowing costs and an interpretation of full second-order arithmetic in a graph of real conversions where size two always works.

For unrestricted borrowing we classify all tests on characteristic-zero domains given by pairs of integer tensors. They are exactly the effectively enumerable disjunctions of tests asking for an algebraic root integral over the domain. One fixed tensor pencil with one variable entry represents every such test. The corresponding inclusion order on catalytic theories is inclusion up to Galois conjugacy of the rings of integral algebraic constants.
\end{abstract}

\section{Introduction and main results}

A tensor $X$ restricts to a tensor $Y$ if independent linear maps on the three sites take $X$ to $Y$. A catalyst allows the maps to act jointly on each site and its share of an auxiliary tensor. The auxiliary tensor must come back exactly. This gives two distinct questions about resources. Which conversions become possible at all? How much auxiliary space does a successful conversion require?

Consider the tensor $J_d$ with a single matrix slice $I_d$. If $X\bo J_d$ restricts to $Y\bo J_d$, one can reuse the same auxiliary tensor on as many copies of $X$ as desired. Reversing this observation presents a difficulty. A joint restriction on many copies need not display any individual conversion, and an arbitrary auxiliary tensor need not provide any block decomposition by identities.

We give a family in which arbitrary borrowed tensors admit an exact reduction to identities. The cost retained is a rank in a matrix space. If a catalyst of format $u\times v\times w$ works and its slice space contains a matrix of rank one, borrowing is unnecessary for this family. If its least nonzero rank is $d$, then $J_d$ works even when none of the given slices has rank $d$. The dimension recovered this way controls every factor of a suitable matching of two lists.

\subsection{The rank and the spectrum}

Tensors have three sites of finite positive sizes. Rings are commutative with identity unless an algebra of matrices is explicitly used. We write $X\to_R Y$ for restriction by three matrices over $R$. We group like sites in the product $\bo$, and write $X\cp_R Y$ if
\[
 X\bo C\ \to_R\ Y\bo C
\]
for some nonzero tensor $C$ over $R$. The width of $C$ is the greatest of its three side lengths. With a domain $R$ and fraction field $F$, put
\[
 W_C=\operatorname{span}_F\{C_i\},\qquad
 \rho(C)=\min_{0\ne w\in W_C}\rk_F w,
\]
where the $C_i$ are its first-site slices. This minimum rank belongs to the study of rank distance in matrix spaces \cite{Delsarte}. It differs from the tensor invariant called slice rank. In particular $\rho(J_d)=d$. We distinguish two spectra
\begin{align*}
 \spec_R(X,Y)&=\{d\ge1:X\bo J_d\to_R Y\bo J_d\},\\
 \spec_R^*(X,Y)&=\{\rho(C): C\ne0,\ X\bo C\to_R Y\bo C\}.
\end{align*}
The first is always contained in the second. Padding a catalyst with zeros increases its format while preserving its minimum nonzero rank.

A B\'ezout domain is a domain in which every finitely generated ideal is principal. Examples include fields, principal ideal domains and certain non-Noetherian rings needed below.

\begin{main}[Exact product spectra]\label{main:matching}
Given a finite system of noncommutative polynomial equations with integer coefficients and two lists of central scalar parameters $p,q$, one can construct three-tensor pencils $A(p), B(q)$ of one format. Each parameter occupies one entry equal to that parameter. All remaining entries are zero or one.

Over every B\'ezout domain $R$, for every $n\ge1$ and arbitrary lists of parameter values in $R$, put
\[
 X=\bt_{f=1}^n A(p_f),\qquad
 Y=\bt_{g=1}^n B(q_g).
\]
Let $D_{fg}$ be the set of positive integers $d$ for which the system at $(p_f,q_g)$ has a solution in $\Mat_d(R)$, using scalar parameters times the identity. Then
\begin{equation}\label{eq:matching}
 \spec_R^*(X,Y)=\spec_R(X,Y)=
 \bigcup_{\pi\in S_n}\ \bigcap_{f=1}^n D_{f,\pi(f)}.
\end{equation}
The minimum width is the least element of this set, interpreting the minimum of the empty set as infinity.
\end{main}

The finite format depends on the presentation alone. Formula \eqref{eq:matching} is a perfect matching test at a common size. For repetitions of one input pair all powers have exactly the same two spectra.

For example there are a fixed binary target and a pencil with one varying entry such that the minimum width for a list of positive integers $a_1,\ldots,a_n$ is exactly
\[
 \operatorname{lcm}(a_1,\ldots,a_n).
\]
This can be their product. The conclusion holds even if all sites can mix the factors and even if the coefficient domain is replaced by any additively torsion-free nonzero ring.

\subsection{Arithmetic from cofinite spectra}

Over the reals the action at a fixed $d$ is particularly simple to describe logically. For fixed formats and a polynomial input family the restriction equations are polynomial. Tarski's theorem implies that membership of $d$ in the identity spectrum is a semialgebraic relation \cite{Tarski}. A different situation arises on asking whether only finitely many sizes fail.

\begin{main}[The graph of cofinite spectra]\label{main:graph}
There are fixed real three-tensor pencils $A(x),B(y)$, each with one varying entry in $[0,1]$ and all remaining entries binary, such that every pair admits $J_2$. Join $x$ in one copy of the interval to $y$ in a disjoint copy when $\spec_\R(A(x),B(y))$ is cofinite. The undirected graph in adjacency alone interprets, without parameters, the natural numbers with addition and multiplication and their entire power set with membership. Its first-order truth problem is computably many-one equivalent to full second-order arithmetic truth.

The graph is unchanged at every positive equal power. Its edge predicate can equivalently ask whether any catalyst of odd minimum nonzero matrix rank works. For lists of the same positive length, cofiniteness is equivalent to a perfect matching by edges.
\end{main}

The edge relation is a countable union of semialgebraic sets given by an effective procedure. The logical complexity comes from quantifying over vertices in a single graph. On these particular real inputs a catalyst always exists.

\subsection{Theories of coefficient domains}

For the remaining results we range over all characteristic-zero domains and forget the size of the borrowed tensor. Define
\[
 \Cat(R)=\{(X,Y): X,Y\text{ integer three-tensors},\
                       X\cp_R Y\}.
\]
Choose an algebraic closure of $\operatorname{Frac}R$ and identify its algebraic constants with $\bQ$. Write
\[
 T_R=\{\alpha\in\bQ:\alpha\text{ is integral over }R\}.
\]
For example $T_\Z=\alg$ is the ring of all algebraic integers. Changing the identification acts by an element of $\Gal(\bQ/\Q)$.

\begin{main}[Effective lists and one entry]\label{main:lists}
As $(X,Y)$ ranges through all pairs of integer tensors, the predicates on characteristic-zero domains given by $X\cp_R Y$ are exactly the following tests. Given a computably enumerable list of polynomials in $\Z[z]$, ask whether some polynomial on the list has a root in $T_R$.

Both translations are effective. Each list has a pair of binary tensors, and all lists together admit one fixed pair of binary tensors $U,B$ and a fixed coordinate $a$ with $U_a=0$. For each nonnegative program index $e$ the test of its list is
\[
 U+eE_a\cp_R B,
\]
where $E_a$ is the tensor unit at that coordinate.
\end{main}

The uniformity in $R$ is essential. The program supplies neither a description of $R$ nor an algorithm for testing integrality in $R$. Its output polynomials need have no common degree bound. The single varying entry selects the program.

\begin{main}[Galois classification]\label{main:galois}
For characteristic-zero domains $R,S$ one has
\[
 \Cat(R)\subseteq\Cat(S)
 \quad\Longleftrightarrow\quad
 \sigma T_R\subseteq T_S
 \quad\text{for some }\sigma\in\Gal(\bQ/\Q).
\]
Equality of the theories is equivalent to equality of the rings of constants up to Galois conjugacy. Inclusion can already be tested using just binary tensor pairs.
\end{main}

For instance two subrings of the algebraic integers containing $\Z$ have identical catalytic theories. Solubility of integer equations in the two rings may differ even for a single quadratic. The catalyst allows passage to integral extensions. One needs a separate argument to eliminate transcendental coefficients from the site maps.

\subsection{Earlier work and the proof strategy}

Jonathan and Plenio introduced entanglement-assisted transformations for bipartite pure states \cite{JP}. Chen, Chitambar, Duan, Ji and Winter studied tensor rank and stochastic entanglement catalysis for multipartite states \cite{Chen}. The operation here is exact restriction by linear maps. There is no approximation parameter. The comparison with regularized quantities belongs to the wider study of tensor preorders and resource monoids \cite{Strassen,Fritz}. We use no identification of an asymptotic conversion rate with a one-copy catalytic conversion.

The most direct precursor is Barez's marked-pencil method \cite[Sections 3--6]{Barez}. It realizes arbitrary computably enumerable sets in a single entry over characteristic-zero fields. It includes a first-exit argument which extracts matrix equations from a catalyst of arbitrary format. In our proof the scalar sandwich, marking of slice labels and use of a first exit come from that method. At a delay of several steps, the argument of \cite[Section 4]{Barez} makes use of fresh copies of an anchor. Our two end pencils admit an integral matrix map on the intermediate supports that restores the anchor in place. Exact recovery of the catalyst rank requires control of the dimensions carried through the exit. A conversion for one large product also requires recovery of the separate factors when they have different parameters.

The arithmetic questions are related to work of Liu and Liu on Galois orbits for multiplication tensors of orders \cite{LLgalois}, on denominator spectra and minimum catalyst widths \cite{LLwidth}, and on descent of exact tensor catalysis by recognizable series \cite{LLseries}. In particular their width formulas give precise dependence on the copy number for tensors associated with monomial ideals. Our formula concerns a constructed family with a prescribed representation problem. It allows arbitrary lists of different factors. Our unrestricted classification varies the domain, with integer tensors at both ends. It does not classify minimum widths for arbitrary input tensors.

The first part of the paper establishes Theorem~\ref{main:matching}. A separate unit slice lets us isolate one factor by considering low-rank matrices. It creates a difficulty. Under repeated applications of a conversion, information can pass through the separate unit and reappear after a delay. We use a large family of subset sums so that tests on single labels and tests on their differences cost nearly the same. A small invariant subspace then absorbs all the residual terms. The cheapest ordinary label is a common anchor on both sides. We can insert it repeatedly by ordinary matrix multiplication, without borrowing any extra space.

Two facts turn this local calculation into a global conclusion. An ideal of minors cannot decrease strictly on the returning anchor, by a lattice version of Cayley--Hamilton. A Schur complement records different delays for different inputs and gives Hall's inequalities. These steps account respectively for integrality and simultaneous matching.

The second part uses two ways to pass between matrices and scalar arithmetic. Commuting copies of the relations for $\mathfrak{sl}_2$ yield dimension formulas, and odd dimension singles out real witnesses after complexification. A different system uses a chain of weights to evaluate a polynomial whose length is encoded within the solution. The coefficient matrices need not be scalar, but the traces of their weight blocks are prescribed. Rumely's theorem on integral points \cite{Rumely} and a descent argument for nonfree finite algebras connect the resulting polynomial tests with arbitrary coefficient domains.

\section{Slices, products and lattices}\label{sec:slices}

We use a rectangular matrix convention for the last two tensor sites. An $a\times b\times c$ tensor $T$ has a pencil
\[
 T[x]=\sum_{i=1}^a x_i T_i,\qquad T_i\in\Mat_{b\times c}(R).
\]
Thus $T\to_R T'$ means that there are matrices $H,L,P$ with
\[
 L T[H x]P=T'[x]
\]
identically in formal slice variables. Here $H$ is the transpose of the first-site map, and the transpose at the last site has been absorbed into $P$. The criterion uses equality of coefficients and applies over finite fields as well.

\subsection{Grouping the sites}

For two tensors $T,T'$ the slices in $T\bo T'$ are $T_i\otimes T'_j$. The tensor symbol on matrices denotes the Kronecker product. Reassociations or simultaneous permutations of tensor factors at the three sites are changes of bases over $\Z$. This makes the reuse of a catalyst literal. For example, given $T\bo C\to S\bo C$ and $T'\bo C\to S'\bo C$, apply the first conversion with the identity on $T'$. Then apply the second with the identity on $S$. The composite is
\[
 T\bo T'\bo C\to S\bo S'\bo C.
\]
There is no requirement that the catalyst be symmetric in its three indices or even that its three dimensions coincide.

\begin{lem}[Padding]\label{lem:padding}
Adding zero coordinate spaces at arbitrary sites of either tensor leaves both spectra and the set of individual successful catalysts unchanged.
\end{lem}
\begin{proof}
There are restrictions in both directions, by inclusion and coordinate projection. Tensor each with the identity on the catalyst and compose. The same proof applies with extra factors present.
\end{proof}

We shall use a separate coordinate in the source and target which is part of the construction before padding. Unlike a padded coordinate it has its own nonzero slice.

\subsection{Linear algebra over a B\'ezout domain}

A lattice in a finite-dimensional $F$-vector space will mean here a finite free $R$-submodule spanning that space. We recall the elementary facts we need. In particular no assumption on the existence of arbitrary Smith normal forms is required. For context on the distinction between B\'ezout and elementary divisor domains see Kaplansky \cite{Kaplansky}.

\begin{lem}\label{lem:bases}
Let $R$ be a B\'ezout domain.
\begin{enumerate}
\item Every finitely generated submodule of a finite free module is free.
\item If $W\subset F^b$ is an $F$-linear subspace, $W\cap R^b$ is a free direct summand spanning $W$.
\item If a rectangular matrix $w$ over $R$ has rank $d$, there are invertible row and column operations over $R$ reducing it to a $d\times d$ block $V$ of nonzero determinant and zeros elsewhere. The ideal of its $d$-minors is $(\det V)$.
\end{enumerate}
\end{lem}

\begin{proof}
For the first assertion project onto the first coordinate. The image is a finitely generated ideal. If it is nonzero, lift one generator to split off a free summand of rank one. The complementary kernel is generated by the projections of the original generators to that summand's complement. It lies in a free module with one fewer coordinate. When the ideal is zero one can simply drop the first coordinate. Induction proves the claim.

Write $W$ as the kernel of finitely many linear forms and clear their denominators. The map on $R^b$ formed from these forms has free image by the first assertion. Lifting its basis splits off the kernel as a direct summand. The kernel is therefore finitely generated, hence free, and clearing denominators on a basis of $W$ verifies the spanning assertion.

For the third assertion take a basis adapted to the kernel of $w$ in its source. In its target take a basis adapted to the intersection of the rational image with the target lattice. Complements are free by the first assertion. This gives the block $V$ with the required rank. Cauchy--Binet in the two directions proves equality of the ideals of minors before and after the basis changes.
\end{proof}

\begin{lem}\label{lem:det}
An automorphism $G$ of a finite-dimensional $F$-space mapping a lattice into itself, and whose inverse maps a possibly different lattice into itself, preserves both lattices in both directions. If $a,b\in R$ are nonzero and $(a^k)\subseteq (b^k)$ for some $k\ge1$, then $(a)\subseteq(b)$.
\end{lem}
\begin{proof}
The determinant and its inverse lie in $R$, by writing each operator in the corresponding lattice basis. Apply the adjugate formula. For the ideal assertion divide out a generator of $(a,b)$ to arrange $(a,b)=R$. Then $(a^k,b)=R$ by expanding a power of a B\'ezout identity, so $b$ is a unit.
\end{proof}

\subsection{An automorphism attached to a restriction}

Call a pencil split injective when its coefficient map into the free module of rectangular matrices has an $R$-linear left inverse. The inverse can use all entries. Tensoring left inverses shows that products of such pencils remain split injective.

\begin{prop}\label{prop:auto}
Let $T,S$ be split injective pencils with the same number $a$ of slices. Suppose $T\bo C\to_R S\bo C$ with $C\ne0$. Put $W=W_C$. On $W^a$ define
\[
 T[z]=\sum_i T_i\otimes z_i,\qquad
 S[z]=\sum_i S_i\otimes z_i.
\]
There are rectangular matrices $L,P$ over $R$ and an $F$-linear automorphism $G$ of $W^a$ satisfying
\begin{equation}\label{eq:auto}
 L T[z] P=S[Gz]\qquad(z\in W^a).
\end{equation}
The automorphism preserves in both directions the arrays with entries in the lattice of matrices $W_R=W\cap\Mat_{v\times w}(R)$ for $C$ of format $u\times v\times w$.
\end{prop}
\begin{proof}
Take the two matrix-side maps from the restriction. The output slice span over $F$ is contained in the image of the source slice span under $M\mapsto LMP$. Each span has dimension $a\dim W$. Indeed the first-site slices span all arrays in the formula, and the split inverse, acting on the original matrix coordinates alone, recovers all coefficients. This proves equality of spans and the existence and invertibility of $G$.

Applying the output split inverse over $R$ shows $G(W_R^a)\subseteq W_R^a$. In the other direction use the $R$-span $\Lambda$ of the actual slices of $C$. Each output slice is, by the original first-site map, an $R$-linear combination of the images of input slices. Hence $\Lambda^a\subseteq G(\Lambda^a)$. Both modules are lattices by Lemma~\ref{lem:bases}. Apply Lemma~\ref{lem:det}.
\end{proof}

There may be many linear dependencies among the given slices of $C$. In particular it would be insufficient to invert the first-site map of a restriction on the original array of all slice indices without first passing to the slice span. The two lattices above also need not be equal. For a single matrix $2I$ over $\Z$, for instance, the span of the actual slice omits $I$ and the saturated lattice contains it.

\section{Encoding simultaneous matrix equations}\label{sec:circuits}

We construct $A(p),B(q)$ for Theorem~\ref{main:matching}. Start with a finite list of equations in a free associative algebra with coefficients in the polynomial ring on $p,q$ over $\Z$. Matrix solutions are unital. In particular a central parameter $a$ acts by $aI$ in every size. The construction uses a scalar target for the matrix side of a small core pencil, later embedded as one diagonal block.

\subsection{The core pencil}

Write the given system by a circuit with named variables for intermediate results, using the unit, addition, subtraction, multiplication in the prescribed order, and equality. Zero is a difference and all integers can be built by these operations. Introduce variables for the values of the parameters and impose them separately. Copy inputs by equality whenever necessary to use distinct positions in a sum of matrix units. The system with auxiliary variables is equivalent in every matrix size to the original one, as evaluation fixes the auxiliaries.

Number the variables $1,\ldots,s-1$, reserving index $0$. Write $E_{ij}$ for a matrix unit of size $s$. A matched label consists of a matrix $M_i$ and a scalar $N_i$. Use the following ordinary labels. In subscripts a variable denotes its index.
\[
\begin{array}{lcc}
 \toprule
 \text{purpose}&M_i&N_i\\ \midrule
 \text{anchor}& E_{00}&1\\
 \text{tie for each }X&E_{X0}+E_{0X}&0\\
 X=1&E_{X0}&1\\
 X=Y&E_{X0}+E_{0Y}&0\\
 Z=XY&E_{Z0}+E_{XY}&0\\
 Z=X+Y&E_{X0}+E_{Y0}+E_{0Z}&0\\
 Z=X-Y&E_{X0}+E_{0Y}+E_{0Z}&0\\
 \bottomrule
\end{array}
\]
For each source parameter $a$ represented by $X$, use one special label $(E_{0X}+aE_{00},0)$. For each target parameter $b$ represented by $Y$, use one special label $(E_{Y0},b)$. All entries except the indicated parameters are binary.

\begin{lem}[Normalized core]\label{lem:core}
Over any commutative ring the circuit has a size $d$ solution if and only if there is a simultaneous sandwich
\[
 P(M_i\otimes I_d)Q=N_i I_d
\]
on all labels, with the initial block column $P_0$ and initial block row $Q_0$ both $I_d$. Every block has size $d$.
\end{lem}
\begin{proof}
Put the solution variables in the remaining block columns of $P$ and their negatives in the corresponding block rows of $Q$. Then the multiplication equation, for example, reads $Z-XY=0$. The special labels give $-X+aI=0$ and $Y=bI$. Conversely the ties give $Q_i=-P_i$ for every positive index, and the table yields exactly the required equations in the stated order.
\end{proof}

\subsection{Diagonal entries that distinguish labels}

Use each ordinary label in triples and add redundant anchor triples until the number $N$ of ordinary labels is divisible by six and meets the bounds below. Use each special label once. Place an anchor first, then the other ordinary labels followed by the $t$ special labels. Thus $m=N+t$. The scalar pencil $N(x)=\sum N_i x_i$ will always have its argument displayed to distinguish it from the count $N$. Put $M(x)=\sum M_i x_i$.

Our diagonal marker $L(x)$ will contain many sums of slice variables. The following choices give generous strict gaps and allow all field characteristics. Put
\[
 K=2^{m-1},\qquad D=2^{N/3+t},\qquad b=2(D+s+1).
\]
Choose $N$ so that
\begin{equation}\label{eq:bounds}
 N\ge20(t+1),\qquad K>100N^3 b.
\end{equation}
This is effective since the exponential rate of $K$ exceeds that of $b$.

The entries of $L(x)$ are the following, with all repetitions retained.
\begin{enumerate}
\item For each subset of the $m$ labels meeting at least one ordinary triple in just one or two labels, take the sum of the variables of the subset.
\item For $1\le i\le N$ take $(N^2+i)b$ copies of $x_i$.
\item For $1\le i\le N,\ 1\le j\le t$ take $(3N/2+j)b$ copies of $x_i+x_{N+j}$.
\end{enumerate}
The first rule omits precisely $D$ subsets, since a choice on every ordinary triple must be all or none to be omitted, and special labels impose no condition. The second and third rules produce strict rank gaps within the much larger contribution of the first.

With one additional label $0$ take the pencils
\begin{align}
 A[x_0,x]&=[x_0]\oplus M(x)\oplus L(x),\label{eq:source}\\
 B[x_0,x]&=[x_0]\oplus N(x)\oplus L(x).\label{eq:target}
\end{align}
The dependence on $p,q$ is suppressed. Zero padding on the last two matrix sites gives a common format. We discard it by Lemma~\ref{lem:padding}. These pencils are split injective. Read $x_0$, then the ordinary singleton entries, and subtract an ordinary variable from a mixed pair for every special variable.

\begin{lem}[Separating specialization]\label{lem:kill}
Over a rational function field extending any given field, there are slice values for which both cores vanish and every marker entry is invertible, simultaneously for all parameter choices.
\end{lem}
\begin{proof}
Set every special coordinate to zero and each ordinary triple to $u,v,-u-v$ with two independent indeterminates for each triple. Every repeated core contribution cancels. The partial sum on a triple of any one or two of its variables is a nonzero linear form in every characteristic. Sums from other triples involve independent variables. The singleton and mixed-pair entries also remain nonzero.
\end{proof}

The special parameters must not be repeated, since the desired number of positions carrying a given parameter is one. Simply using all subsets in the first rule would create zero diagonal entries in this specialization. The loss $D$ accounts for exactly the positions discarded for this reason.

\subsection{Construction of the forward restriction}

A size $d$ solution yields $A(p)\bo J_d\to_R B(q)\bo J_d$. Indeed extend the two matrix-side maps of Lemma~\ref{lem:core} by the identities on the marker and on the separate unit, all tensored there with $I_d$. On the first site take the identity. The simultaneous slice identities are exactly the tensor equality. This part works for every commutative ring.

If the right side of \eqref{eq:matching} contains $d$, apply these restrictions along the given matching, reusing the returned $J_d$ and permuting the outputs. This proves the inclusions from right to left. The rest of the proof establishes the more demanding assertion that the rank of \emph{each} successful auxiliary space supplies a matching.

\section{A rank calculation for product pencils}\label{sec:rank}

Fix a nonzero catalyst and write $W=W_C$, $\rho=\rho(C)$. On substituting matrices $w_i\in W$ for the coefficients of $L(x)$, a diagonal position becomes a matrix block. All its nonzero values have rank at least $\rho$. We will count these positions first, then pass to tensor products. The argument avoids selecting a generic coefficient in a finite field.

\begin{lem}[Subset counts]\label{lem:subset}
For any nonzero list in $W^m$ at least $K-D$ entries from the first rule are nonzero. For a list with one entry $w\ne0$ and all others zero, or with entries $w,-w$ in two distinct positions and zeros elsewhere, at most $K$ such entries are nonzero. For two distinct positions carrying $w,-w'$ with $w,w'\ne0$ and $w\ne w'$, at least $3K/2-D$ are nonzero.
\end{lem}
\begin{proof}
Before omissions, toggle inclusion of a fixed nonzero coordinate. This partitions the subsets into $K$ pairs whose two sums differ, proving the first bound. A single filled position contributes exactly on the subsets containing it. Two opposite entries contribute precisely when one position is included. For $w\ne w'$ a subset containing both also contributes, giving another $2^{m-2}$ positions. At most $D$ positions were omitted.
\end{proof}

Let $r_i$ be the number of nonzero marker entries on the $i$th basis vector. The last two rules contribute
\begin{equation}\label{eq:cost}
 \begin{cases}
 b\big(N^2+i+\sum_{j=1}^t(3N/2+j)\big),&i\le N,\\
 bN(3N/2+j),&i=N+j.
 \end{cases}
\end{equation}
In particular these contributions increase with gaps at least $b$. To check the transition at $N$, the ordinary expression divided by $b$ is at most
\[
 N^2+N+t(3N/2+t)\le 1.13N^2
\]
by \eqref{eq:bounds}, while the special expression is at least $1.5N^2$. Both are at most $1.6N^2$. The first rule contributes between $K-D$ and $K$, so
\begin{equation}\label{eq:gaps}
 r_{i+1}> r_i+s,\qquad
 K-D\le r_i\le K+1.6N^2b .
\end{equation}

\begin{lem}\label{lem:multi}
For a tuple with at least two nonzero coordinates, the last two rules together have at least $2N^2 b$ nonzero entries. Consequently its marker rank is strictly larger than $(r_i+s)\rho$ for every label $i$.
\end{lem}
\begin{proof}
Two nonzero ordinary positions suffice by the singleton counts. If there are no nonzero ordinary positions, each nonzero special one contributes at least $3N^2 b/2$. In the remaining case use one nonzero ordinary variable and all mixed pairs between a nonzero special variable and the zero ordinary variables. These supply at least
\[
 (N^2+(N-1)3N/2)b\ge 2N^2b.
\]
Add the subset lower bound from Lemma~\ref{lem:subset}. Since $0.4N^2 b>D+s$, the rank conclusion follows.
\end{proof}

Put $S=4N^2 b$. A source pencil at a basis vector multiplied by $w$ of rank $\rho$ has rank at most $(r_i+s)\rho$. At the difference of two such vectors with the same $w$ it has rank at most $(K+S)\rho$. For the latter use the subset count, twice the bound on \eqref{eq:cost} and the core side $s$. We record the inequalities that will be used to compare these bounds:
\begin{align}
 2(S+D)&<K-D,\label{eq:cheap}\\
 K+S&<3K/2-D,\label{eq:distinct}\\
 K+S&<\min\{2(K-D),(K-D)^2\}.\label{eq:products}
\end{align}
Each follows from \eqref{eq:bounds}.

\subsection{Support in a product}

A product label is a word in $\{0,1,\ldots,m\}^n$. Its support is the set of positions using a nonzero letter. We reserve the term \emph{empty block} for the matrix block belonging to the all-zero word. This word carries a coefficient in $W$ and can give a nonzero matrix.

On the matrix sites each factor splits into the separate unit and the combined core and marker. Tensor the splittings. Row and column spaces then split over subsets of the factors, and the product pencil has only diagonal support blocks. For any coefficient array $z$ in $W$ the rank is the sum of the ranks of these blocks. The order of the rows and columns used to display this decomposition has no effect on ranks.

\begin{lem}[Product bound]\label{lem:prod}
If the part of $z$ on a fixed support of size $k>0$ is nonzero, that block alone costs rank at least $(K-D)^k\rho$. This holds on either side of a conversion.
\end{lem}
\begin{proof}
Project in each active factor to the diagonal marker positions. The resulting block is diagonal with matrix entries obtained by tensoring the scalar marker evaluations. Take an $F$-linear functional on $W$ nonzero on one of the coefficients of the support. Applying this functional to the entries of the diagonal produces a scalar evaluation array of the tensor product of $k$ copies of the marker code.

The code here is the image of the linear map from $F^m$ listing the marker entries. This map is injective and its nonzero images have Hamming weight at least $K-D$. For two injective codes of minimum weights $d_1,d_2$, a nonzero word in their tensor product has a nonzero column, hence at least $d_1$ nonzero rows, each of which has weight at least $d_2$. Induction gives the product bound for any number of factors. Injectivity ensures that the chosen coefficient array yields a nonzero word. Each detected position before applying the functional contributes rank at least $\rho$.
\end{proof}

The use of a functional here detects positions only. We do not compare ranks of matrices before and after an arbitrary linear projection of the matrix entries.

\section{Returning through the anchor}\label{sec:exit}

Suppose $X\bo C\to_R Y\bo C$ for the products in Theorem~\ref{main:matching}. Use Proposition~\ref{prop:auto} with $T=X$ and $S=Y$, writing $\mathcal X[z],\mathcal Y[z]$ for the corresponding matrix pencils so that
\begin{equation}\label{eq:basic}
 L_0\mathcal X[z]P_0=\mathcal Y[Gz].
\end{equation}
Here $L_0,P_0$ are fixed matrices over $R$. Let $\mathcal H$ be the coefficient space of all arrays of $W$-valued product labels.

\subsection{Two subspaces}

Let $\mathcal H_0$ be the sum of the empty block's coefficient space and the singleton supports with label 1 only. For a singleton at any factor the anchor produces exactly $r_1+1$ unit entries, on distinct rows and columns, before tensoring with its coefficient. The source and target agree up to the extra zero rows and columns on the source. There are therefore fixed matrices $L_1,P_1$ over $R$ such that
\begin{equation}\label{eq:recycle}
 L_1\mathcal Y[z]P_1=\mathcal X[z]\qquad(z\in\mathcal H_0).
\end{equation}
Use the identity on the empty block, coordinate inclusions on the anchor positions of the singleton blocks and zeros elsewhere. These definitions are compatible because distinct supports have disjoint row and column blocks.

In particular if a subspace $V$ has $G^i V\subseteq\mathcal H_0$ for $1\le i<l$, then for all $z\in V$
\begin{equation}\label{eq:iterate}
 (L_0 L_1)^{l-1}L_0\mathcal X[z]P_0(P_1P_0)^{l-1}
       =\mathcal Y[G^l z].
\end{equation}
No tensor powers of an auxiliary anchor have been inserted. This identity is the reason the final dimension can be exactly $\rho$.

The second subspace, denoted $\mathcal U$, is the span over $F$ of the arrays on the empty support with coefficient of rank strictly below $(K-D)\rho$. A linear combination of such generators may have higher rank. We use the bound on individual generators only.

\begin{lem}\label{lem:cheap}
$G\mathcal U=\mathcal U$. In particular an array outside $\mathcal U$ cannot enter it at any iterate.
\end{lem}
\begin{proof}
By \eqref{eq:basic} the image of each generator has rank below the indicated bound in the output pencil. By Lemma~\ref{lem:prod} it is purely empty and its only coefficient thus has rank below the bound. Hence $G\mathcal U\subseteq\mathcal U$. Since $G$ is invertible and the dimension is finite, equality follows.
\end{proof}

\subsection{The exit calculation}

For $1\le f\le n$ and $1\le i\le m$, write $e_{f,i}\otimes w$ for a coefficient array with just $w$ at the singleton label $i$ of factor $f$. Here $e_{f,i}$ is a basis vector in the space of all product labels. Choose $w$ of rank $\rho$ in $W$ and fix $f$. Put $v_i=e_{f,i}\otimes w$.

\begin{lem}[First exit]\label{lem:exit}
There is a least $l\ge1$ such that one of the $G^l v_i$ lies outside $\mathcal H_0$. At this time there are a factor $g$, a matrix $w'\in W$ of rank $\rho$ and arrays $u_i\in\mathcal U$ satisfying
\begin{equation}\label{eq:exit}
 G^l v_i=e_{g,i}\otimes w'+u_i\qquad(1\le i\le m),
 \qquad u_1=0.
\end{equation}
The time $l$ and the factor $g$ may depend on both $f$ and $w$.
\end{lem}

\begin{proof}
If every positive iterate of every $v_i$ belonged to $\mathcal H_0$, the span of all those positive iterates would be an invariant subspace also under $G^{-1}$. It would contain $v_2$, which is impossible. At the least exit time, \eqref{eq:iterate} applies on the span of the $v_i$. In particular all the rank bounds for singleton tests and their differences hold at this time.

\emph{Shape of a nonempty output.} At least one $G^l v_i$ has a nonempty support. For any image with a nonempty support, \eqref{eq:products} and Lemma~\ref{lem:prod} force exactly one such support, a singleton. Lemma~\ref{lem:multi} and the input bound $(r_i+s)\rho$ allow only one nonzero label there. Its index cannot exceed $i$ by \eqref{eq:gaps}. The remaining empty coefficient has rank at most
\[
 (K+S)\rho-(K-D)\rho=(S+D)\rho.
\]

\emph{No missing labels.} Suppose another image is purely empty. Test the difference with the nonempty image just considered. The same nonempty component remains. The bound on the difference leaves at most $(S+D)\rho$ for the rank of the difference on the empty block. By subadditivity the purely empty image has rank at most $2(S+D)\rho$. By \eqref{eq:cheap} it then lies in $\mathcal U$, contradicting Lemma~\ref{lem:cheap}. Hence all images have the preceding shape and their empty residuals belong to $\mathcal U$.

\emph{One factor and one matrix.} If two singleton outputs used different factors, the difference would have rank at least $2(K-D)\rho$ by disjoint supports, contrary to \eqref{eq:products}. Thus the factor $g$ is common. The first label goes to the first by the index bound. There is another output label by the definition of exit. For any two distinct output labels the coefficient matrices must be equal. Otherwise Lemma~\ref{lem:subset} gives a difference of rank at least $(3K/2-D)\rho$, violating \eqref{eq:distinct}. Comparing across distinct labels proves equality of all coefficients, including any that use the same output label.

\emph{Exact labels and rank.} If two inputs went to the same label, their difference would now map to $\mathcal U$, which is impossible. The resulting permutation has each image index at most the input index, so it is the identity. Finally the anchor input has rank exactly $(r_1+1)\rho$. Its output singleton costs $(r_1+1)\rk w'$ with $\rk w'\ge\rho$. This forces equality and a zero empty component there.
\end{proof}

The estimate on differences has two uses. It synchronizes the matrices for distinct output labels, and it prevents a singleton from disappearing entirely into the empty block. The second use needs the near equality of the singleton and difference costs afforded by the subset sums.

\subsection{Restriction to one matched pair}

Projection onto the singleton output block of $g$ in \eqref{eq:iterate} kills the empty residuals. The input in that identity has only the singleton block of $f$. Thus there are fixed matrices $P,Q$ over $R$ such that
\begin{equation}\label{eq:pair}
 P\big((M(x)\oplus L(x))\otimes w\big)Q
       =(N(x)\oplus L(x))\otimes w'
\end{equation}
for all formal coefficients $x$, with parameters $p_f,q_g$ respectively. Scaling $w,w'$ together by a nonzero element of $R$ leaves the identity unchanged. In particular we may and do take both matrices over $R$. The projected restriction alone does not yet imply that it can be normalized over $R$. We prove the required equality of determinant ideals next.

\section{Integral extraction at the minimum rank}\label{sec:minors}

For a matrix $U$ over $R$ let $I_a(U)$ be the ideal generated by its $a$-rowed minors. Cauchy--Binet gives
\[
 I_a(PUQ)\subseteq I_a(U)
\]
for arbitrary compatible matrices. In a block diagonal sum of $h$ copies of a rank-$d$ matrix the ideal of $hd$-minors is $I_d(U)^h$. Indeed a nonzero minor of that size must take the same number of rows and columns from each block, and at most $d$ of each, forcing $d$ throughout. Conversely every product of $h$ generating minors occurs.

\begin{lem}[Recurrence of minors]\label{lem:recurrence}
Let $G$ preserve a lattice $\Lambda$ in both directions. Let $B$ be a linear map from $\Lambda$ to rectangular matrices over $R$. For $z\in\Lambda$ and $a\ge1$ suppose the ideals $I_a(B(G^k z))$ are nonincreasing in $k\ge0$ under inclusion. Then they are all equal.
\end{lem}
\begin{proof}
Each $a$-minor of $B(v)$ is an integral linear functional on $v^{\otimes a}$ in $\Lambda^{\otimes a}$ by expanding its determinant. No division by $a!$ is involved. Let $T=G^{\otimes a}$ on this finite free module. Its characteristic polynomial has unit constant coefficient, so Cayley--Hamilton expresses $T^{-1}$ as a polynomial in $T$ with coefficients in $R$. For any $l\ge1$, multiply the polynomial for $T^{-l}$ by $T^l$. The result expresses the identity operator as an $R$-linear combination of powers $T^k$ with $k\ge l$.

Apply this expression to $z^{\otimes a}$ and then to each of the specified functionals. All resulting minors at times $k\ge l$ lie in $I_a(B(G^l z))$ by assumption, so the same holds at time zero. This is the reverse containment.
\end{proof}

\begin{prop}[Conservation on the anchor]\label{prop:det}
In \eqref{eq:exit}, after the common scaling above, one has
\[
 I_\rho(w)=I_\rho(w').
\]
\end{prop}
\begin{proof}
Set $z=e_{f,1}\otimes w$ and $a=(r_1+1)\rho$. We show inductively that every $G^k z$ lies in $\mathcal H_0$ and $\mathcal Y[G^k z]$ has rank at most $a$. The assertion holds at zero. At the next step \eqref{eq:recycle} followed by \eqref{eq:basic} does not increase rank, so the bounds of Section~\ref{sec:rank} exclude two nonempty supports, any larger support, two labels in one singleton or any label above 1. This proves the induction. Intermediate outputs supported entirely on the empty block are allowed.

The same two integral multiplications show that all ideals of $a$-minors along this orbit are nonincreasing. Use Proposition~\ref{prop:auto} for the lattice and Lemma~\ref{lem:recurrence} with the output pencil. At times $0,l$ we have pure anchors by \eqref{eq:exit}. The block calculation gives
\[
 I_\rho(w)^{r_1+1}=I_\rho(w')^{r_1+1}.
\]
These ideals are principal and nonzero. The last part of Lemma~\ref{lem:det} in both directions yields the assertion.
\end{proof}

The proof avoids recurrence in any finite quotient of $R$. Finiteness of residue fields would be inappropriate, for example, over a polynomial ring in one variable over an infinite field.

\subsection{Removing the marker}

Apply Lemma~\ref{lem:bases} to $w,w'$. Change bases in \eqref{eq:pair} on the auxiliary rows and columns, absorbing the inverse changes into the two outside matrices. Discard the zero input rows and columns, which contribute nothing, and select the corresponding nonzero blocks on the output. The resulting identity has the form
\begin{equation}\label{eq:compressed}
 \widetilde P\big((M(x)\oplus L(x))\otimes V\big)\widetilde Q
       =(N(x)\oplus L(x))\otimes V',
\end{equation}
where $V,V'$ are square of order $\rho$ and have nonzero associate determinants. The two outside matrices have entries in $R$. We have made no assumption of diagonalizability over the coefficient ring.

Partition the outside matrices according to core and marker, in that order. The two marker-to-marker blocks $\widetilde P_{22},\widetilde Q_{22}$ are square of the same size. Specialize $x$ as in Lemma~\ref{lem:kill} over the indicated extension field. The marker equation becomes
\[
 \widetilde P_{22}(L(x)\otimes V)\widetilde Q_{22}=L(x)\otimes V'.
\]
The right side is invertible. Hence the two square blocks are invertible there. The off-diagonal equations have zero right sides and now force
\[
 \widetilde P_{12}=0,\qquad \widetilde Q_{21}=0.
\]
These blocks are constant, so the vanishing holds over $R$. For unrestricted coefficients the core output consequently comes entirely from the source core.

Write the remaining core matrix row and column in blocks $P_i,Q_i$ of size $\rho$, indexed from zero to $s-1$ (these letters are local to the core). Their equation is
\begin{equation}\label{eq:core}
 \sum_{i,j} M(x)_{ij}P_i VQ_j=N(x)V'.
\end{equation}
The anchor gives $P_0 VQ_0=V'$. Taking determinants and using Proposition~\ref{prop:det} shows $\det P_0$ and $\det Q_0$ are units. Now normalize over $F$ by setting
\[
 X_i=P_0^{-1}P_i,\qquad Z_j=V Q_j Q_0^{-1}V^{-1}.
\]
The initial blocks are identity and \eqref{eq:core} gives
\[
 \sum_{i,j}M(x)_{ij}X_i Z_j=N(x)I_\rho.
\]
Although the formula for $Z_j$ uses $V^{-1}$, each $X_i$ is integral. The ties force $Z_i=-X_i$ for $i>0$, proving integrality of every block. Lemma~\ref{lem:core} yields a solution of the original matrix system on $(p_f,q_g)$ of size exactly $\rho$.

\begin{cor}\label{cor:exit}
Every output factor obtained by the first exit for input factor $f$ and a rank-$\rho$ coefficient $w$ is adjacent to $f$ in the graph whose edges are $\rho\in D_{fg}$.
\end{cor}

\section{From individual exits to simultaneous matching}\label{sec:hall}

Individual exits provide at least one neighbor per factor. Their times need not agree, and the same output factor might have been chosen for many inputs. We now use the entire linear transformation to obtain the necessary dimension inequalities. The relevant identity is a Schur complement over a field of rational functions, as in the transfer matrices of linear systems \cite{Kailath,Zhang}.

Write $\mathcal H=\mathcal H_0\oplus\mathcal Z$ using the complementary coordinates. In these blocks set
\[
 G=\begin{pmatrix}A_0&B_0\\ C_0&D_0\end{pmatrix},
 \qquad
 T(t)=D_0+t C_0(I-tA_0)^{-1}B_0
\]
with a fresh indeterminate $t$. Consider $T(t)$ as an endomorphism of $\mathcal Z$ after extending scalars to $F(t)$.

\begin{lem}\label{lem:transfer}
$T(t)$ is invertible. With $v_2=e_{f,2}\otimes w$ and $l,g,w'$ from Lemma~\ref{lem:exit}, it satisfies
\begin{equation}\label{eq:transfer}
 T(t)v_2=t^{l-1}e_{g,2}\otimes w'.
\end{equation}
\end{lem}

\begin{proof}
Subtract $t^{-1}$ times the projection onto $\mathcal H_0$ from $G$. The determinant of the result is a polynomial in $t^{-1}$ with constant term $\det G\ne0$. The upper left block $A_0-t^{-1}I$ is invertible over $F(t)$, since its determinant has nonzero leading coefficient as a polynomial in $t^{-1}$. Block elimination leaves the lower right block
\[
 D_0-C_0(A_0-t^{-1}I)^{-1}B_0=T(t).
\]
It too is invertible.

Read its power series at zero. Starting from any $v\in\mathcal Z$, apply $G$, record the $\mathcal Z$ component and retain only the $\mathcal H_0$ component for the next step. The recorded components are
\[
 D_0v,\ C_0B_0v,\ C_0A_0B_0v,\ C_0A_0^2B_0v,\ldots
\]
which are precisely the coefficients of $T(t)v$ in increasing powers of $t$. For $v_2$ the first $l-1$ records vanish. Until that time all iterates have been retained in their entirety. At time $l$, \eqref{eq:exit} gives the record $e_{g,2}\otimes w'$ and the retained part is $u_2\in\mathcal U$. Every later record vanishes by Lemma~\ref{lem:cheap}. This proves \eqref{eq:transfer} in the power series ring and hence as a rational identity.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{main:matching}]
Let $V_{\min}$ be the span in $W$ of the matrices of rank $\rho$. It has positive finite dimension. For any collection $I$ of input factors let $\Gamma(I)$ denote its neighbors at size $\rho$. By \eqref{eq:transfer} and Corollary~\ref{cor:exit}, after scalar extension the operator $T(t)$ maps
\[
 \bigoplus_{f\in I} e_{f,2}\otimes V_{\min}
 \quad\text{into}\quad
 \bigoplus_{g\in\Gamma(I)} e_{g,2}\otimes V_{\min}.
\]
It suffices to check this assertion on the rank-$\rho$ generators, which is why the varying delays do not require a common choice of $l$. Injectivity gives
\[
 |I|\dim_F V_{\min}\le |\Gamma(I)|\dim_F V_{\min}.
\]
Hall's theorem \cite{Hall} yields a perfect matching. This proves the missing inclusion in \eqref{eq:matching}. The minimum rank of any catalyst is at most either of its two matrix dimensions. The identity catalyst $J_\rho$ has width $\rho$, proving the width assertion.
\end{proof}

\subsection{What the dimension argument preserves}

The matching is obtained by linear independence, so it need not encode the action of the given site matrices on all the higher supports. In particular the theorem does not require the original conversion to factor as a permutation followed by independent maps. It produces another conversion that uses the same minimum rank. The replacement may change all three site maps as well as the catalyst.

For a fixed edge its set of allowable dimensions is closed under addition by taking direct sums of representations. For a list with some matching by individually soluble edges there is a simultaneous dimension, since a common multiple of finitely many working sizes works by repetition. To minimize the dimension one needs the intersections in \eqref{eq:matching}. The union in that formula is important. A direct sum of two representations belonging to different permutations need not solve any single matching problem at the sum of the two sizes.

\section{Ordinary restrictions over arbitrary rings}\label{sec:schemes}

The same pencils have a useful property in size one even when the coefficient ring is not a domain. It is important here to extract equations exactly. A test only on the residue fields could miss nilpotent terms in the parameters.

For a fixed pair of tensors $X,Y$ let $\mathcal W(X,Y)$ be the scheme of triples of site maps representing a restriction. It is affine, defined by equality of coefficients of the two tensors. In this section start with a finite presentation of an affine scheme $\mathcal V$ over $\Z[p,q]$. Use the circuit for its equations, treating products in the given order. If desired add equations imposing commutation of the original witness variables. They do not affect the scalar scheme. The pencils remain those of Theorem~\ref{main:matching}.

\begin{thm}[Scheme retraction]\label{thm:scheme}
For every $n\ge1$, over the parameter base with $n$ copies of each list of parameters, there is a natural split map of schemes
\[
 \mathcal W\left(\bt_f A(p_f),\bt_g B(q_g)\right)
   \longrightarrow
   \coprod_{\pi\in S_n}\prod_f \mathcal V(p_f,q_{\pi(f)}).
\]
The products on the right are fiber products over the parameter base. In particular over any commutative ring a restriction exists if and only if, on a finite clopen decomposition of its spectrum, there are perfect matchings by soluble pairs. For repeated parameters a restriction of the powers is equivalent to an ordinary point of $\mathcal V(p,q)$ over the original ring.
\end{thm}

\begin{proof}
We use rings of points and naturality, as in the functorial description of affine schemes \cite{EisenbudHarris}. Discard padded zeros. More precisely, projection of output coordinates and inclusion of source coordinates map triples for padded tensors to triples for the unpadded tensors. The reverse construction, by projection at the source and inclusion at the output, is a section of this map.

For an ordinary restriction, its first-site transpose $H$ is square and satisfies $L\mathcal X[Hz]P=\mathcal Y[z]$. Applying a split inverse of the output coefficient map shows that $H$ has a left inverse over the parameter ring specialized to our point. By determinants it is invertible. Put $G=H^{-1}$. This commutes with any base change.

\emph{Field calculation.} Over a field, $G$ takes the empty coefficient to a nonzero multiple of itself. A singleton basis vector can have at most one output singleton with one label, by the same bounds as in Section~\ref{sec:rank}. This time an output purely on the empty block is excluded immediately by invertibility since the empty space is one-dimensional and invariant in both directions. The map modulo the empty block on the span of singletons is injective. It consequently permutes the singleton basis vectors up to nonzero multiples. The index bound of \eqref{eq:gaps} implies all label indices are preserved. Indeed the sum of the indices is unchanged under a permutation. For two different labels in the same factor, the difference bound forces their output factors to be equal, and then forces their nonzero multipliers to agree by Lemma~\ref{lem:subset}. Hence $G$ specifies a permutation of the factors.

\emph{Clopen decomposition.} Apply this calculation over all residue fields of the specialized ring $R$. For any permutation the locus of primes where it is chosen is open. It suffices to require that for each input factor the coefficient from label 1 to label 1 in its proposed output factor be nonzero modulo the prime. These conditions are finite intersections of principal opens. They form a finite disjoint open cover as the permutation varies. Thus each piece is also closed and gives a direct factor of $R$ by an idempotent. The partition is preserved by arbitrary base change since the residue field pattern is unchanged by field extension.

Work on one piece and fix a matched pair $f,g$. Projecting the two matrix sites to the singleton block of $g$ on inputs of support $f$ gives
\begin{equation}\label{eq:ring}
 P(M(x)\oplus L(x))Q=N(K'x)\oplus L(K'x),
\end{equation}
where $K'$ is the matched block of $G$ on slice labels. At every prime it reduces to a nonzero scalar times identity. Entries at other supports disappear by projection whether or not they vanish over $R$.

\emph{Killing the off-diagonal terms.} Use the indeterminates of Lemma~\ref{lem:kill} in \eqref{eq:ring}. On passing to any residue field and its rational function field the right marker is invertible, so both constant marker-to-marker blocks $P_{22},Q_{22}$ are invertible in every residue field. Their determinants are units in $R$. Each specialized diagonal entry of $L(x)$ is a linear form having a unit coefficient. Such forms are regular elements in the polynomial ring over $R$, by an invertible linear change of variables. In the two off-diagonal equations cancel these forms and the two invertible blocks to obtain $P_{12}=Q_{21}=0$ over $R$.

\emph{Recovering the slice action.} For unrestricted $x$ we now have
\[
 P_{22}L(x)=L(K'x)Q_{22}^{-1}.
\]
If the row uses the marker form $u$ and the column uses $v$, this says, as row vectors,
\[
 (P_{22})_{ij}v=(Q_{22}^{-1})_{ij}\, uK'.
\]
For $u\ne v$ their binary supports are distinct and nonempty. There is a two-column minor equal to $1$ or $-1$ in the pair $v,u$, by choosing a column in their symmetric difference and one in the other support. The same minor for $v,uK'$ is a unit by reduction at all maximal ideals. Hence both coefficients in the preceding display vanish.

For each $u$ choose a coordinate where it is one and let $\lambda_u$ be that coordinate of $uK'$. It is a unit by reduction at maximal ideals. Reading that coordinate in every same-form column and substituting back gives
\[
 (Q_{22}^{-1})_{ij}\,(uK'-\lambda_u u)=0
\]
for all columns of the row, including the already vanishing different-form columns. Since the row generates the unit ideal, $uK'=\lambda_u u$.

All ordinary singletons and all pairs of ordinary labels occur. The singleton and pair equations force a common multiplier $\lambda$ on the ordinary rows of $K'$. For a special label, pair it in turn with two different ordinary labels. Its row is in the two coordinate spans of these pairs, hence supported on its own coordinate only. Either pair equation now gives the same multiplier $\lambda$. Thus $K'=\lambda I$ exactly.

\emph{Retraction.} The core equation becomes $P_{11}M(x)Q_{11}=\lambda N(x)$. The product of the two anchor entries is the unit $\lambda$. Divide by these two entries on the respective sides. The normalized core gives a point of the requested fiber for the matched pair by Lemma~\ref{lem:core}. All operations commute with change of rings. The clopen decomposition and the resulting tuples of points give the asserted morphism.

Conversely, on each specified piece assemble the normalized core sandwiches from the given points, use the identities on the markers and separate units, and permute the factors simultaneously at the three sites. Glue by the idempotents. The resulting triples give back the chosen permutation on each piece and the exact original normalized core entries, because inactive factors contribute unit entries. This is the required section. In the zero ring there is a unique map from its empty spectrum to either scheme. For repeated parameters glue one solution from each nonempty piece to obtain a solution over $R$.
\end{proof}

\begin{cor}
Every affine scheme of finite type over $\Z$ is a retract of the restriction scheme of a pair of binary three-tensors, and the same pair works at every common positive power.
\end{cor}
\begin{proof}
Use a finite presentation over the Noetherian ring $\Z$. On every component of the disjoint union project to the first factor of $\mathcal V^n$, and use the diagonal section on the identity permutation component.
\end{proof}

\begin{ex}[An infinitesimal restriction test]
Use the scalar equation $X^2=p$ over $R=k[\epsilon]/(\epsilon^2)$ for a field $k$, with $p=\epsilon$. Every residue field gives a point. If $(a+b\epsilon)^2=\epsilon$, then $a^2=0$ forces $a=0$ and the coefficient of $\epsilon$ in the square is zero. Thus no ordinary restriction exists at any equal power. Nevertheless the matrix
\[
 \begin{pmatrix}0&\epsilon\\1&0\end{pmatrix}
\]
squares to $\epsilon I_2$. The constructive direction gives $J_2$ at every power. This example works also in characteristic two.
\end{ex}

\section{Commutative systems and degrees of points}\label{sec:degrees}

When the original equations are commutative we impose commutation of the original variables in the noncommutative presentation. For every pair use the same commutative affine scheme $\mathcal V$. Let $R$ be a B\'ezout domain with fraction field $F$. For a fixed specialization write
\[
 \Delta_R=\{[L:F]: L/F\text{ finite},\
       \mathcal V(L)\text{ has a point integral over }R\}.
\]
A point is integral here when every affine coordinate is integral. For a subset $\Delta$ of the positive integers let $\langle\Delta\rangle_+$ denote the set of finite nonempty sums from $\Delta$, with repetition allowed.

\begin{thm}[Degree spectrum]\label{thm:degree}
The exact set of representation sizes with commuting variables is $\langle\Delta_R\rangle_+$. In particular the minimum width for the corresponding pair at every equal power is the least extension degree of an integral point. For arbitrary matched lists use the sets $\langle\Delta_R(p_f,q_g)\rangle_+$ in \eqref{eq:matching}.
\end{thm}
\begin{proof}
Take a solution of size $d$ over $R$ and let $A$ be the commutative unital $F$-algebra generated by the matrices. The $A$-module $F^d$ admits a composition series by finite dimension. Its simple quotients are residue fields of $A$, since a nonzero vector generates each simple quotient and its annihilator is a maximal ideal. On each quotient the images of the matrices are a point of $\mathcal V$ integral over $R$ by the original monic characteristic polynomials. Dimension additivity gives the required sum. This proof does not use separability or reducedness of the algebra.

Conversely for a point in $L$ let $L_0$ be the subfield generated by the coordinates and $F$. The $R$-algebra generated by the coordinates is module-finite by integrality. It is a lattice of rank $[L_0:F]$. Indeed its $F$-span is a finite-dimensional domain over $F$, hence a field equal to $L_0$. Choose an $F$-basis of $L_0$ and clear denominators on finitely many module generators. The module becomes isomorphic to a finitely generated submodule of a finite free module, hence is free by Lemma~\ref{lem:bases}. Multiplication gives a matrix solution of size $[L_0:F]$. Repeat it $[L:L_0]$ times to obtain the prescribed size. Block sums realize arbitrary sums.
\end{proof}

\begin{ex}[Two distinct congruence conditions]
Over $\Z$ use
\[
 (X^2+1)(X^3-2)=0.
\]
Either factor supplies integral generators of degree two or three. The first is irreducible over $\Q$ and the second is Eisenstein at two. By the tower law all field degrees belong to $2\N_{>0}\cup3\N_{>0}$. The identity spectrum is therefore all sizes at least two. In particular size five is possible without any point defined over a degree-five field. The representation can have two simple factors of different types.
\end{ex}

\begin{cor}[Universal implications for ordinary restrictions]
It is computably enumerable complete to decide, from two pairs of binary tensors, whether existence of the first ordinary restriction implies existence of the second over every commutative ring. The same conclusion holds when both pairs are first raised to the same prescribed positive power.
\end{cor}
\begin{proof}
For membership, form the coordinate ring of the first restriction scheme. Over it the first restriction has the universal witness. If the second has a witness over this ring, specialization supplies one for any solution of the first over any ring. Conversely the asserted implication applies to the universal witness. Existence over the finitely presented ring is enumerable by trying polynomial representatives for the entries together with certificates that all required differences are combinations of the defining equations.

For hardness use an identity restriction as the first pair. A witness for the second over $\Z$ is sufficient and necessary. The Davis--Putnam--Robinson--Matiyasevich theorem \cite{DPR,Mat,MatiBook} supplies a polynomial with integer witnesses representing a computably enumerable complete subset of $\N=\{0,1,\ldots\}$, using sums of four squares for natural variables. Build the input integer by a circuit from the unit. Theorem~\ref{thm:scheme} gives binary tensors and preserves the assertion at each power.
\end{proof}

\section{Which sets of sizes can occur?}\label{sec:semigroups}

The dimension sets in Theorem~\ref{main:matching} admit a description without reference to tensors. In this section an additive set is a subset of the positive integers closed under addition. We allow the empty set. We work with the family of pencils constructed from the matrix presentations. No analogous restriction on the spectra of unrelated tensors is assumed.

\begin{lem}\label{lem:semigroup}
Every nonempty additive set $D$ is finitely generated. If its greatest common divisor is $g$, then it is contained in the positive multiples of $g$ and contains all sufficiently large multiples of $g$.
\end{lem}
\begin{proof}
Let $a$ be its least element. In every occurring residue class modulo $a$ choose the least member. All other members of that class are obtained by adding copies of $a$. The occurring residue classes form a nonempty set closed under addition in a finite cyclic group. Such a set is a subgroup, since positive multiples give zero and additive inverses. This subgroup is exactly the group generated by $g$ modulo $a$, by the integer B\'ezout identity for the finite generators just found. Above the largest chosen member every positive multiple of $g$ is therefore present.
\end{proof}

\begin{prop}[All finite unions]\label{prop:unions}
The spectra of single pairs in Theorem~\ref{main:matching}, as the presentation and its specialization vary, are exactly the additive sets. Those for arbitrary lists are exactly the finite unions of additive sets. Each realization in the converse direction can be chosen with binary tensors working simultaneously over every B\'ezout domain.
\end{prop}

\begin{proof}
Each $D_{fg}$ is additive, so the forward claims follow by intersection and union. We construct the converse using matrix units.

For a nonempty set of generators $a_1,\ldots,a_h$ impose the equations of a product of full matrix algebras. Use variables $U^{(l)}_{ij}$ for $1\le i,j\le a_l$ with
\[
 U^{(l)}_{ij}U^{(r)}_{st}
   =\delta_{js} U^{(l)}_{it}
 \quad\text{when }l=r,
 \qquad
 \sum_{l,i} U^{(l)}_{ii}=I,
\]
and prescribe zero for the product when $l\ne r$. The diagonal idempotents split the space over the fraction field, and within factor $l$ the subspaces have equal dimension by mutual matrix-unit isomorphisms. Thus every solution has size $\sum_l a_l b_l$ with integers $b_l\ge0$. Conversely a direct sum of $b_l$ copies of each natural integral representation works. For the empty set use $I=0$.

To realize a union $D_1\cup\cdots\cup D_h$ with $h\ge1$, prescribe $h$ input and $h$ output indices. Give edge $(1,j)$ dimension set $D_j$ and every other edge all positive sizes. Then a permutation using $(1,j)$ can always be completed, and its dimension condition is exactly $D_j$.

One matrix system implements this table. Use scalar parameter lists with one coordinate per input and output index, specialized to distinct standard basis vectors. Multiply each equation for a given pair by the product of the indicated coordinate parameters. Use separate witness variables for different pairs. Only the active pair is constrained, and every inactive variable may be set to zero. All specializations are binary, so the result follows by Theorem~\ref{main:matching}.
\end{proof}

\begin{cor}
For these pencils every product spectrum eventually coincides with a finite union of sets of multiples. It is cofinite exactly when one of its matchings has a cofinite spectrum.
\end{cor}
\begin{proof}
Apply Lemma~\ref{lem:semigroup} to the intersections for each permutation. If each nonempty intersection has greatest common divisor at least two, their union misses every prime larger than all these divisors.
\end{proof}

\begin{ex}
Take the union of positive multiples of two and positive multiples of three by the two-by-two construction. Sizes two and three each work on the product, but size five does not. This is possible because the matching chosen for size two must differ from the one for size three. Merely taking the direct sum of the two auxiliary identity matrices does not give the required first-site map. The first site of $J_d$ is one-dimensional at every size.
\end{ex}

The description by finite generators is a structural assertion. It gives no uniform algorithm to recover those generators from a presentation. The next section provides a single family for which even bounding the least element is impossible on the soluble instances.

\section{Integer weights and exact additive spectra}\label{sec:weights}

We use the elementary finite-dimensional representation theory of $\mathfrak{sl}_2$, in a form that keeps track of dimension as well as the integral weights. For the classical background see \cite{Humphreys,FH}. We give the details to specify normalization and the integral models. The operators used to enforce integrality below are ordinary matrices of unknown common size.

\subsection{One weight system}

Use the relations
\begin{align}
 [H,E]&=2E,& [H,F_-]&=-2F_-,&[E,F_-]&=H,\label{eq:sl}\\
 Z^2&=(H+I)^2+4F_-E,&
 [Z,H]&=[Z,E]=[Z,F_-]=0.\label{eq:cas}
\end{align}
Here $[A,B]=AB-BA$. The subscript distinguishes the lowering operator from the fraction field.

\begin{lem}[Signed integers]\label{lem:integer}
Over any characteristic-zero field each eigenvalue of $Z$ in a nonzero solution is a nonzero signed integer of absolute value at most the dimension. For either sign of $k\ge1$, a solution of size $k$ over $\Z$ has $Z=\pm kI$.
\end{lem}
\begin{proof}
Pass to an algebraic closure and take an eigenspace of $Z$. It is invariant under the three other operators. Choose an eigenvalue $\lambda$ of $H$ there with $\lambda+2$ absent and an eigenvector $v\ne0$ for it. This is possible by finiteness and characteristic zero. Then $Ev=0$. The nonzero $F_-^j v$ have distinct weights $\lambda-2j$, so there is a least $k>0$ with $F_-^k v=0$. The commutators give
\begin{equation}\label{eq:raise}
 E F_-^j v=j(\lambda-j+1) F_-^{j-1}v\qquad(j\ge1).
\end{equation}
Indeed the induction step adds the weight $\lambda-2j$ to the coefficient at stage $j$. At $j=k$ the right side must vanish and hence $\lambda=k-1$. Evaluating \eqref{eq:cas} on $v$ gives the signed integer assertion, including $k$ bounded by the dimension.

For the converse use the basis $v_0,\ldots,v_{k-1}$ with out-of-range vectors zero and put
\begin{align*}
 H v_j&=(k-1-2j)v_j,&F_-v_j&=v_{j+1},\\
 E v_j&=j(k-j)v_{j-1},&Z v_j&=\pm k v_j.
\end{align*}
The weight shifts give the first two commutators. Subtracting $j(k-j)$ from $(j+1)(k-j-1)$ gives $k-1-2j$. Finally $(k-2j)^2+4j(k-j)=k^2$, proving the square identity.
\end{proof}

\subsection{Commuting systems}

Use $h\ge1$ copies of \eqref{eq:sl}--\eqref{eq:cas}, requiring all matrices belonging to distinct quadruples to commute. This last requirement makes the dimension cost multiplicative. We will also use commuting scalar operators $X_1,\ldots,X_b$ commuting with the quadruples. They can have nontrivial Jordan forms. The word scalar here indicates their role in the commutative equations.

\begin{lem}[Dimension accounting]\label{lem:product}
Over an algebraically closed field of characteristic zero the representation space has a filtration invariant under all the indicated matrices. On each successive quotient the $Z_\nu$ and $X_i$ are scalar, with $Z_\nu=z_\nu I$ for nonzero signed integers $z_\nu$, and the quotient has dimension
\[
 \prod_{\nu=1}^h |z_\nu|.
\]
Any polynomial identities in the commuting variables hold on these scalar tuples.
\end{lem}
\begin{proof}
Choose a nonzero joint eigenspace of the $Z_\nu$ and $X_i$ by restricting one eigenspace at a time. It is invariant under all triples. The $H_\nu$ there commute. Choose a joint eigenvalue tuple $\lambda$ such that no tuple obtained from it by adding two in one coordinate occurs. There are only finitely many tuples and successive such increases cannot cycle in characteristic zero. A common eigenvector $v$ for this tuple is killed by every raising operator.

For each index let $k_\nu$ be the first positive exponent at which the corresponding lowering operator kills $v$. The previous calculation gives $\lambda_\nu=k_\nu-1$ and $|z_\nu|=k_\nu$. For all tuples $0\le j_\nu<k_\nu$ consider
\[
 \prod_\nu F_{-,\nu}^{j_\nu}v .
\]
Each vector is nonzero by applying the respective powers of the raising operators and using \eqref{eq:raise}. They are independent by their distinct joint weights. Their span is invariant under every lowering operator because of the vanishing endpoint and cross commutation. The raising identity proves invariance under every raising operator as well. The remaining invariances and scalar assertions follow from the eigenspace choices. This gives the first term of the filtration, and induction on the quotient dimension finishes the proof.
\end{proof}

\begin{thm}[Diophantine dimension sets]\label{thm:additive}
For any integer polynomial $f(p,q,z_1,\ldots,z_h)$ with $h\ge1$, there are pencils as in Theorem~\ref{main:matching} for which the edge set of sizes at integer parameters is
\[
 D_{ij}=
 \left\langle
 \left\{\,\prod_{\nu=1}^h |z_\nu|:
 z\in(\Z\setminus\{0\})^h,\quad f(p_i,q_j,z)=0\right\}
 \right\rangle_+ .
\]
This one formula holds over every characteristic-zero B\'ezout domain.
\end{thm}
\begin{proof}
Use the commuting quadruples and impose $f(p,q,Z_1,\ldots,Z_h)=0$. The filtration over an algebraic closure of the fraction field gives necessity. Characteristic zero makes the scalar identities ordinary integer equalities. Conversely, tensor the integral models of Lemma~\ref{lem:integer}, letting each quadruple act on its own factor. This supplies each generator of the indicated additive set. Block sums supply the whole set. Apply Theorem~\ref{main:matching}.
\end{proof}

\subsection{Width over coefficient rings with nilpotents}

A statement about minimum rank over a fraction field requires a domain. The width conclusions of the last theorem extend to arbitrary additively torsion-free rings because the positive models are defined over $\Z$. A point of care is that reducing an auxiliary tensor modulo a maximal ideal can make it zero.

\begin{lem}[Retaining an auxiliary tensor]\label{lem:nil}
Let $R$ be a nonzero commutative ring with torsion-free additive group. If a pair of integer tensors admits a catalyst of given format over $R$, it admits a catalyst of that same format over some field of characteristic zero.
\end{lem}
\begin{proof}
Pass to $A=R\otimes_\Z\Q$. The map from $R$ is injective by torsion-freeness. Let $I\ne0$ be the ideal of $A$ generated by the finitely many catalyst entries. Choose a maximal ideal $\mathfrak m$ containing its annihilator. Then $I_{\mathfrak m}\ne0$, since otherwise a product of finitely many elements outside $\mathfrak m$ would annihilate all generators. Nakayama's lemma \cite{AM} gives
\[
 I/\mathfrak m I\ne0.
\]
Choose an $A/\mathfrak m$-linear functional on this quotient detecting one of the entries. Apply it to the classes of the entries, and reduce the site matrices modulo $\mathfrak m$. The equations are homogeneous linear in the catalyst entries when the maps are fixed. Thus the new tensor is nonzero and the equations hold over the residue field, which contains $\Q$.
\end{proof}

\begin{cor}[A least common multiple law]\label{cor:lcm}
For a single fixed pencil with one variable entry, and a fixed binary target, the minimum width for any nonempty list of positive input entries $a_i$ and as many copies of the target is
\[
 \operatorname{lcm}(a_1,\ldots,a_n)
\]
over every additively torsion-free nonzero ring. The identity spectrum consists of exactly the positive multiples of this integer.
\end{cor}
\begin{proof}
In Theorem~\ref{thm:additive} take $f=z_1-p$. The edge set in each row is the set of positive multiples of $a_i$. All working sizes have integral identity witnesses. Lemma~\ref{lem:nil} transfers the field lower bound for width. For the identity spectrum reduce the original site maps over any characteristic-zero residue field after tensoring with $\Q$. The identity tensor survives unchanged.
\end{proof}

For instance on the entries $6,10,15$ a single returned $J_{30}$ suffices, and every auxiliary tensor has matrix dimensions at least 30 in any conversion. On pairwise coprime entries the minimum is the product of the individual costs. Repeating any of the factors incurs no further cost.

\subsection{No recursive upper bound under arbitrary repetition}

\begin{thm}\label{thm:nobound}
There is one integer input position in a fixed binary source and a fixed binary target for which the set of nonnegative inputs admitting a catalyst is computably enumerable complete, simultaneously over all nonzero additively torsion-free rings. There is no total recursive upper bound in the input on the least successful width on affirmative instances, even if one may choose a positive common power and the coefficient ring. Over characteristic-zero B\'ezout domains the same assertion holds for the least possible $\rho(C)$.
\end{thm}

\begin{proof}
Choose a polynomial representing a computably enumerable complete set by the Davis--Putnam--Robinson--Matiyasevich theorem. One may take integer witnesses by using four squares for natural variables. Replace each signed witness by a difference of two nonzero signed integers. Use the resulting polynomial in Theorem~\ref{thm:additive} with the input as its sole source parameter. All affirmative models can be taken over $\Z$. Necessity for rings follows by Lemma~\ref{lem:nil} and for every positive common power by Theorem~\ref{main:matching}.

Suppose a chosen affirmative witness has width at most $b$. In the resulting field its $\rho$ is at most $b$. By the additive formula at least one represented tuple has product of absolute values at most $b$. None of its coordinates is zero, so every absolute value is at most $b$. A total recursive upper bound would therefore decide the complete set by testing finitely many integer tuples. The proof for a bound directly on $\rho$ over the specified domains uses the same formula without changing the field or the ring.
\end{proof}

The additive structure and Lemma~\ref{lem:semigroup} say that there is a finite set of generators on each input. The theorem shows why this observation alone cannot make the spectra uniformly accessible. The obstruction concerns the size of a representation. No bound on the height of its entries was used.

\section{Real witnesses in odd dimension}\label{sec:real}

We next prove that the two dimensions of complexity visible in Theorems~\ref{main:matching} and~\ref{thm:additive} can be separated. Borrowing may always be possible with an auxiliary tensor as small as $J_2$ while the question whether almost all sizes work expresses both integer and real existential quantification.

\begin{defn}
Call a relation on $[0,1]^2$ mixed existential if it has the form
\begin{equation}\label{eq:mixed}
 \exists n\in\Z^k\ \exists v\in\R^b \quad P(x,y,n,v)=0
\end{equation}
for a finite list of integer polynomials. Either tuple may be empty.
\end{defn}

Finite conjunctions are obtained by taking all equations together after renaming bound variables. For a finite disjunction combine the equations of each branch into a sum of squares and multiply these sums. An unused variable may take any value. Rational coefficients can be cleared and inequalities can be included, since
\[
 r\ge0\ \Longleftrightarrow\ \exists u\in\R\ \ r=u^2,
 \qquad r>0\ \Longleftrightarrow\ \exists u\in\R\ \ ru^2=1.
\]
An arbitrary computably enumerable relation on integer variables can also be required in \eqref{eq:mixed}. Use the Diophantine representation theorem on natural variables with signed integers encoded by differences. Conversely the differences can be prescribed by polynomial equations and the nonnegativity of integer representatives by four integer squares.

\begin{ex}[Effective open sets]
An effectively open subset relative to the unit square is a union of an enumerable list of open rational rectangles, intersected with the square. Quantify over a tuple of numerators and positive denominators for the endpoints of a rectangle in the list. The list predicate is computably enumerable, and membership in the open rectangle is expressed by four strict inequalities after clearing positive denominators. This gives a mixed existential presentation.
\end{ex}

\begin{thm}[Cofinite identity test]\label{thm:odd}
For every mixed existential relation $P_*$ there are pencils $A(x),B(y)$ with only $x,y$ as variable entries, respectively, and otherwise binary, such that every pair allows every positive even identity size. For every $x,y$ the following are equivalent.
\begin{enumerate}
 \item $P_*(x,y)$ holds.
 \item An odd identity size works.
 \item An arbitrary catalyst of odd minimum nonzero matrix rank works.
 \item The identity spectrum is cofinite.
\end{enumerate}
These statements remain equivalent at each positive common power.
\end{thm}

\begin{proof}
Create a matrix system with an idempotent $e$ commuting with all variables. Impose equations on its two parts by multiplying each polynomial on the left by the corresponding projection $1-e$ or $e$. The zero part has just one equation on a fresh variable $L$,
\[
 L^2=-I.
\]
On the one part use $k$ commuting quadruples as in Lemma~\ref{lem:product}, one per integer variable. Introduce commuting real matrices $V_1,\ldots,V_b$ that commute with every quadruple, and impose
\[
 P\big(xI,yI,(Z_1-I)/2,\ldots,(Z_k-I)/2,V_1,\ldots,V_b\big)=0
\]
after clearing powers of two. For $k=0$ the part using quadruples is empty, or one may introduce an unused integer variable. All these are noncommutative equations with the two allowed scalar parameters. Apply Theorem~\ref{main:matching}.

On every even-dimensional space take $e=0$ and let $L$ be a direct sum of two-by-two real complex structures. Give the remaining variables arbitrary values commuting with $e$. If there is a scalar witness to \eqref{eq:mixed}, take $e=I$ and use $z_i=2n_i+1$. Each is a nonzero odd signed integer. Tensoring the representations of Lemma~\ref{lem:integer} gives the odd dimension $\prod_i|2n_i+1|$, and real witnesses can act by their scalar values. This proves sufficiency for an odd size.

Conversely, take a solution in odd dimension. The kernel of $e$ is even-dimensional, since a real operator squaring to $-I$ cannot have odd dimension by taking determinants. Hence the image of $e$ has odd dimension. Complexify this image and decompose it into simultaneous generalized eigenspaces of the $Z_i$ and the $V_j$. For completeness, split first by the generalized eigenspaces of one operator. All commuting operators preserve these summands, so one can repeat the decomposition with each of them. The resulting joint summands are invariant under all triples. Complex conjugation permutes the summands by conjugating their tuples of eigenvalues. Every nonreal tuple and its conjugate have the same dimension, hence contribute even total dimension.

At least one summand of odd dimension therefore has a real tuple of eigenvalues. Apply Lemma~\ref{lem:product} on that summand. On every successive quotient the scalar tuple must equal this same tuple, since each relevant operator differs from its eigenvalue by a nilpotent on the whole summand. Its dimension is consequently a positive multiple of $\prod_i |z_i|$, where all $z_i$ are nonzero signed integers. Odd dimension makes every $z_i$ odd. The numbers $(z_i-1)/2$ are integers and the eigenvalues of the $V_j$ are real. The imposed equations on a quotient give exactly the required witness.

For these pencils the identity sizes are closed under addition by the block sums of the matrix representations. Since two is present, one odd size supplies every larger integer. Conversely a cofinite set contains an odd integer. The remaining assertions follow from the two spectra and the power invariance in Theorem~\ref{main:matching}.
\end{proof}

\begin{cor}[Lists]\label{cor:reallists}
For lists from Theorem~\ref{thm:odd}, a cofinite conversion spectrum is equivalent to the existence of a perfect matching by $P_*$, and to success by some catalyst with odd minimum rank. Every list pair of equal length permits $J_2$.
\end{cor}
\begin{proof}
At a successful odd rank Theorem~\ref{main:matching} supplies one matching by edges admitting that odd dimension. Conversely for a matching by $P_*$ take the maximum of its finitely many thresholds for cofinite spectra. That same matching works at every size beyond the maximum. The even-size assertion follows from the complete graph at size two.
\end{proof}

One can also describe the exact odd sizes more closely. Fix a pair of inputs and take the set of all products $\prod_i|2n_i+1|$ from its mixed witnesses. If this set is nonempty with least value $a$, the identity spectrum consists of the positive even numbers and all odd numbers at least $a$. Indeed a successful odd dimension has an odd real summand as above, whose dimension is at least the product for its witness. Conversely the product $a$ works and can be augmented by any even number. Thus cofiniteness does not erase the quantitative information in the smallest odd witness.

\section{A graph interpreting all subsets of the integers}\label{sec:graph}

We now realize Theorem~\ref{main:graph} by applying Theorem~\ref{thm:odd} once. We describe the interpretation explicitly, including how to recover the types without naming either side of the bipartition.

\subsection{Addresses and the graph}

Our vertices lie on two disjoint copies of $[0,1]$. For each of finitely many types on one side choose a separate nondegenerate closed rational interval, with positive gaps between the intervals. Use an increasing rational affine coordinate on it with image $[0,1]$. A type numbered by the natural numbers uses only the normalized addresses
\[
 r_n=\frac{1}{n+1},\qquad n\ge0.
\]
For pairs $(i,j)$ use any fixed computable bijection of $\N^2$ with $\N$, for example $(i+j)(i+j+1)/2+j$. A type parametrized by all reals in the unit interval uses its entire address interval.

The main vertex types are displayed in Table~\ref{tab:types}. The final column will determine the number of degree-one neighbors and can be chosen arbitrarily subject to distinctness and being at least two.
\begin{table}[ht]
\centering
\begin{tabular}{llll}
 \toprule
 Side & Vertex & Index & Leaves\\
 \midrule
 Left & Number $N_i$ & $i\in\N$ & 2\\
 Left & Set $S_s$ & $s\in[0,1]$ & 3\\
 Left & Addition $A_{ij}$ & $(i,j)\in\N^2$ & 4\\
 Left & Product $B_{ij}$ & $(i,j)\in\N^2$ & 5\\
 Right & First port $P_i$ & $i\in\N$ & 6\\
 Right & Second port $Q_i$ & $i\in\N$ & 7\\
 Right & Result port $R_i$ & $i\in\N$ & 8\\
 Right & Membership $M_i$ & $i\in\N$ & 9\\
 \bottomrule
\end{tabular}
\caption{Main types in the unlabelled graph. Each listed vertex has its own private leaves.}\label{tab:types}
\end{table}

Connect $N_i$ to $P_i,Q_i,R_i,M_i$. Connect $A_{ij}$ to $P_i,Q_j,R_{i+j}$, and connect $B_{ij}$ to $P_i,Q_j,R_{ij}$, where the last subscript is the product. These four number edges and three ordered ports distinguish the input roles even when $i=j$.

For the membership edges choose finite unions of rational open intervals $U_i$ with the following property. On the middle-thirds Cantor set, $s\in U_i$ if and only if its digit in position $i+1$ in the expansion using only zero and two is two. At the $(i+1)$st construction stage take the closed basic intervals corresponding to the chosen digit and enlarge each by less than one third of the smallest separating gap at that stage. End intervals can extend beyond $[0,1]$. The resulting intervals are obtained by an algorithm uniform in $i$. No condition on non-Cantor points is needed. Join $S_s$ to $M_i$ if $s\in U_i$.

For each row of the table and each leaf number in that row, reserve an additional interval on the opposite side. At each legal address in the main interval create a neighbor at the identical normalized address in that additional interval. Give it no other neighbors. These are all the edges. Unused addresses in either copy of $[0,1]$ are isolated.

\begin{lem}\label{lem:addresses}
The bipartite adjacency relation just described is mixed existential.
\end{lem}
\begin{proof}
Every restriction to an address interval is given by two rational weak inequalities. In its normalized coordinate $u$ the countable-address condition says $(n+1)u=1$ with $n$ a nonnegative integer. The pairing predicate and all numeric incidence rules are computably enumerable on the indices. In the membership rule, enumerate the rational endpoints of one component of $U_i$ together with $i$. Check its two strict endpoint inequalities on the real coordinate. The leaf equations on the continuum type require equality of normalized coordinates. On countable types include the indicated legality condition for the address. Finite disjunction completes the description.
\end{proof}

\subsection{Recovering the arithmetic structure}

Every main vertex has degree at least two, and its degree-one neighbors are exactly its private leaves. The number of those neighbors is first-order definable in the undirected graph. For each fixed number use distinct variables for the neighbors, impose that each has it as its sole neighbor, and require that every degree-one neighbor is on the list. Neither isolated vertices nor leaves have any degree-one neighbors. Thus each main type is definable by its corresponding count.

On the number type the addition relation on a triple $(u,v,w)$ says that an addition vertex has a common first port with $u$, a common second port with $v$ and a common result port with $w$. The index rules give precisely the graph of addition. Substituting the product type gives multiplication. These formulas give the standard operations on all natural numbers. The constants zero and one are definable respectively as the additive identity and the multiplicative identity.

For a number vertex and a set vertex require that they share a membership vertex. This defines a relation $E$ with
\[
 E(N_i,S_s)\quad\Longleftrightarrow\quad s\in U_i.
\]
On the set type use the definable equivalence relation
\[
 S\sim S'\quad\Longleftrightarrow\quad
 \forall u\text{ of number type }\big(E(u,S)\leftrightarrow E(u,S')\big).
\]
The quotient maps injectively into $\mathcal P(\N)$ by the membership sets. Given any $A\subseteq\N$ the Cantor point
\[
 s_A=\sum_{i\in A} 2\cdot 3^{-i-1}
\]
gives precisely the desired set of members, including the two constant digit sequences. Thus this quotient is the full power set. The interpretation is parameter-free. In particular there is no need for the graph language to select the Cantor vertices themselves.

\subsection{The two truth reductions}

Here full second-order arithmetic means truth in the two-sorted structure
\[
 (\N,\mathcal P(\N);0,1,+,\times,\in)
\]
with all subsets present. This convention also suffices for variables of finite arity by computable pairing. For background on coding in second-order arithmetic see \cite{Simpson}. In reducing truth to the graph, restrict number quantifiers to the number type and set quantifiers to the set type, use $\sim$ for equality on sets and replace all atomic predicates by the formulas just given. Nested terms are translated using their operation graphs. All translated formulas are invariant under changing representatives of set classes, by induction on formulas. This is a computable syntactic translation.

For the reverse reduction encode each real vertex address by a fast Cauchy name for a real in $[0,1]$ and a bit for the part. Such a name is a sequence of rational numbers coded by a set of integers, with an imposed Cauchy bound such as $|r_j-r_k|\le 2^{-j}$ for $k\ge j$. The Cauchy condition, the interval test on the limit and equality of two limits are arithmetical in the names. Rational strict inequalities are witnessed by finite precision. Each countable-address equality is arithmetical as well. The edge rules above therefore give an arithmetical predicate on names, and it respects equality of represented reals. Quantification over graph vertices translates into quantification over such names with a bit, using validity conditions. This gives a computable translation in the reverse direction. One could also use quantifier elimination on the real witnesses at each fixed integer tuple in \eqref{eq:mixed}.

\begin{proof}[Proof of Theorem~\ref{main:graph}]
By Lemma~\ref{lem:addresses} the relation specifying the graph can be used in Theorem~\ref{thm:odd}. Apply that theorem and Corollary~\ref{cor:reallists}. The definable interpretation and the two translations prove the truth claim in the language of adjacency alone.
\end{proof}

The vertex set is uncountable. Neither the standardness of the number sort nor the availability of every set follows merely from an interpretation of a recursively axiomatized theory. Both were established by the actual addresses of this particular graph.

\section{Descent with a larger catalyst}\label{sec:descent}

We now turn to Theorems~\ref{main:lists} and~\ref{main:galois}. They concern unrestricted borrowing for arbitrary integer tensors. The exact rank theorem will enter again only after we have removed transcendental coefficients from the base ring.

Let $R$ be a domain with fraction field $F$ and $\Omega$ an algebraically closed extension field. When the characteristic is zero, fix the copy of $\bQ$ inside $\Omega$ for defining $T_R$. In general $R$ and $T_R$ need not be subrings of one another. The comparison is via $\Omega$.

\subsection{Eliminating the nonzero condition}

Fix the format $(u,v,w)$ of an auxiliary tensor, and let the three matrices $L_1,L_2,L_3$ be potential site maps. For fixed $X,Y$ the expression
\begin{equation}\label{eq:kernel}
 (L_1\otimes L_2\otimes L_3)(X\bo C)-Y\bo C
\end{equation}
is homogeneous linear in the $uvw$ entries of $C$. Its coefficient matrix has polynomial entries in the site maps. We use ordinary tensor products of maps in \eqref{eq:kernel} after grouping sites.

\begin{lem}\label{lem:kernel}
If the site maps and end tensors have entries in $R$, a nonzero catalyst for those maps exists over $R$ if and only if the coefficient matrix in \eqref{eq:kernel} has all $uvw$-column maximal minors of order $uvw$ equal to zero. This holds also if there are too few rows to form those minors.
\end{lem}
\begin{proof}
Over $F$ the condition is precisely a nonzero kernel. Entries of a nonzero vector over $R$ stay nonzero as appropriate under embedding into $F$, and any kernel vector over $F$ can have its denominators cleared by one nonzero factor in $R$. With too few rows the rank condition is automatic.
\end{proof}

In particular the nonzero condition in a catalytic problem at a given format can be dispensed with using polynomial equations only, when the site maps are the remaining unknowns. This will allow specialization to rings where a particular nonzero coefficient could otherwise vanish.

\subsection{Integral coefficients in the maps}

\begin{prop}[Descent]\label{prop:descent}
Suppose $X,Y$ are tensors over $R$. If the site maps have entries in $\Omega$ integral over $R$ and some nonzero auxiliary tensor in $\Omega$ satisfies the conversion, then $X\cp_R Y$. If the map entries generate an $R$-algebra with $h$ module generators including $1$, one can multiply each of the three auxiliary side lengths by $h$.
\end{prop}
\begin{proof}
Write $A$ for the algebra generated by all map entries. A finite list of integral elements generates a module-finite algebra, by successive use of their monic equations. Take a column vector $a=(a_1,\ldots,a_h)^{\mathsf T}$ listing module generators including $1$. For every map entry $b$ there is a matrix $M_b$ over $R$ satisfying
\begin{equation}\label{eq:eigenvector}
 M_b a=b a .
\end{equation}
Indeed, use as row $j$ any expression of $ba_j$ in the generators. They need not be a basis.

Replace every map entry $b$ at each site by the $h\times h$ block $M_b$. Regard the new index at each site as an extra auxiliary coordinate. Over $\Omega$ the resulting matrices work with catalyst
\[
 C\bo(a\otimes a\otimes a).
\]
To verify this assertion, expand each component of the tensor equation as a sum over the old input indices. Every product of three scalar entries of the site maps acts on the three new coordinates by $M_b\otimes M_c\otimes M_d$. By \eqref{eq:eigenvector} the vector $a^{\otimes3}$ is multiplied by $bcd$. The original equality thus gives the new equality componentwise. The new catalyst is nonzero since $a$ has a coordinate equal to one.

The block maps have entries in $R$. Lemma~\ref{lem:kernel} supplies a nonzero catalyst of the enlarged format over $R$, since rank deficiency over $\Omega$ forces the same minors to vanish in $R$.
\end{proof}

There is no simultaneous choice of multiplication tables needed in this argument. For a module with relations the matrices $M_b$ need not be a representation of the algebra $A$. What matters is the common eigenvector identity, with different sites acting on independent copies of that vector.

\begin{cor}\label{cor:integral}
If $R\subseteq S$ is an integral extension of domains, then for end tensors over $R$ a catalytic conversion over $S$ exists exactly when one exists over $R$.
\end{cor}
\begin{proof}
One direction follows by scalar extension along an injection. In the other use the algebraic closure of the fraction field of $S$ in Proposition~\ref{prop:descent}.
\end{proof}

\begin{ex}[Ordinary and catalytic restrictions]
Use the pencil of Theorem~\ref{thm:degree} for $X^2+1=0$. Over $\Z$ the least width is two and the spectrum consists of positive even sizes by the degree formula. Over $\Z[\mathrm i]$ the ordinary restriction already exists. Thus the operation of descending through an integral extension preserves unrestricted success but may have to increase the width.
\end{ex}

The next step concerns the opposite direction. We will show that all the equations on the site maps can be fulfilled in a ring of algebraic numbers, without a hypothesis that the entries of the original maps were algebraic.

\section{Algebraic constants and integral specialization}\label{sec:constants}

Continue with a characteristic-zero domain $R$. Put $T=T_R$. Integrality is closed under sums and products and is transitive \cite{AM}. Thus
\[
 \alg\subseteq T\subseteq\bQ,\qquad \operatorname{Frac}T=\bQ.
\]
The fraction field identity holds since every algebraic number can be multiplied by a nonzero rational integer to make it an algebraic integer.

\subsection{Overrings of the algebraic integers}

The following elementary description will be used in both the specialization proof and the effective construction. For a number field $E$ write $\mathcal O_E$ for its ring of integers. We use unique factorization of fractional ideals and finiteness of the ideal class group, as in \cite{Neukirch,Milne}. Use normalized additive valuations at nonzero prime ideals.

\begin{lem}[Poles]\label{lem:poles}
Let $T'$ be any ring between $\alg$ and $\bQ$ and let $b_1,\ldots,b_h\in E\cap T'$. Let $S$ be the finite set of primes of $E$ at which one of these elements has a pole. For each $\mathfrak p\in S$ choose $c_{\mathfrak p}\in\mathcal O_E$ with
\[
 (c_{\mathfrak p})=\mathfrak p^{m_{\mathfrak p}},\qquad
 m_{\mathfrak p}>0.
\]
Then for $\beta=(\prod_{\mathfrak p\in S}c_{\mathfrak p})^{-1}$ one has
\[
 \mathcal O_E[b_1,\ldots,b_h]
   =\mathcal O_E[\beta]
   =\{b\in E:v_{\mathfrak q}(b)\ge0\text{ for all }\mathfrak q\notin S\}.
\]
In particular $\beta\in T'$ and each $b_i$ is integral over $\Z[\beta]$.
\end{lem}
\begin{proof}
If $b_i$ has a pole at $\mathfrak p$, the fractional ideal
$\mathcal O_E+b_i\mathcal O_E$ has exponent $\min(0,v_{\mathfrak q}(b_i))$ at $\mathfrak q$. Hence it contains $\mathfrak p^{-1}$. The ring on the left contains every positive power of this fractional ideal $\mathfrak p^{-1}$, in particular $c_{\mathfrak p}^{-1}$. This proves it contains $\beta$. Conversely a sufficiently large power of $\prod c_{\mathfrak p}$ clears every pole of any given element integral outside $S$. The displayed equalities follow, also with empty $S$ and $\beta=1$. The last assertion uses integrality of $\mathcal O_E$ over $\Z$.
\end{proof}

\begin{lem}[Principalization]\label{lem:bezout}
Every such $T'$ is a B\'ezout domain.
\end{lem}
\begin{proof}
Choose finitely many elements of $T'$ with at least one nonzero and place them in a common number field $E$. Let $\mathfrak a$ be their fractional $\mathcal O_E$-ideal. Some positive power $\mathfrak a^k$ is principal, say $(a)$. Adjoin a $k$th root $\gamma$ of $a$ to obtain a number field $E'$. Then
\[
 (\mathfrak a\mathcal O_{E'})^k=(\gamma)^k.
\]
The group of nonzero fractional ideals is torsion-free, so $\mathfrak a\mathcal O_{E'}=(\gamma)$. In particular $\gamma$ is an $\mathcal O_{E'}$-linear combination of the given elements and belongs to $T'$. Each of the elements is a multiple of $\gamma$ by an element of $\mathcal O_{E'}\subseteq T'$. This proves principality.
\end{proof}

Lemma~\ref{lem:bezout} permits direct use of Theorem~\ref{main:matching} over $T_R$. No simultaneous Smith reductions at infinitely many local rings need be chosen.

\subsection{Specialization of an affine point}

We state the two external theorems used in this step to make precise the scope of the argument.

\begin{itemize}
\item Rumely's local-global theorem \cite[Theorem 1]{Rumely} applies to a geometrically irreducible affine variety over a number field $E$. There is a point with all coordinates in $\alg$ if for every finite place $v$ of $E$ there is a point in the valuation ring of an algebraic closure of $E_v$.
\item Robinson's quantifier elimination for nontrivially valued algebraically closed fields in the language of divisibility \cite[Theorem 4.4]{Marker} implies that two such fields extending a common valued field agree on sentences with coefficients in that valued field. We use divisibility in the convention $x\mid y$ if $y=xz$ for some $z$ in the valuation ring. In particular $1\mid y$ expresses integrality for the valuation.
\end{itemize}

\begin{thm}[Specialization]\label{thm:specialize}
A finite system of integer polynomial equations with a solution in $R$ has a solution in $T_R$.
\end{thm}

\begin{proof}
Let $a=(a_1,\ldots,a_h)\in R^h$ be a solution, viewed in the chosen algebraically closed field $\Omega$. Its locus $V$ over $\bQ$ is cut out by the kernel of evaluation at $a$ on $\bQ[X_1,\ldots,X_h]$. This kernel is prime. Choose a finite system of generators, and a number field $E$ containing their coefficients. The same equations over $E$ give a geometrically integral affine variety since their base change to $\bQ$ is the prime ideal just chosen. The original integer equations vanish on $V$.

Call a finite prime $\mathfrak p$ of $E$ bad if $V$ has no point integral in the algebraic closure of the local field $E_{\mathfrak p}$. There are only finitely many bad primes. Indeed $V$ has a point over $\bQ$ by the Nullstellensatz. The finitely many coordinates of this point have poles at only finitely many primes of the number field they generate over $E$. At any prime outside their projections use an embedding of this field into an algebraic closure of the completion.

We claim that every bad prime satisfies
\begin{equation}\label{eq:bad}
 \mathfrak p\, R[\mathcal O_E]=R[\mathcal O_E].
\end{equation}
Otherwise choose a maximal ideal of the ring on the right containing the extended ideal. Its contraction to $\mathcal O_E$ is $\mathfrak p$ by maximality of the latter in $\mathcal O_E$. Localize at the chosen ideal and let a valuation ring of the fraction field dominate this local domain. Extend the valuation to $\Omega$. We use the valuation domination and extension theorems \cite{Bourbaki,Stacks}. The valuation is nontrivial on $E$ and induces its $\mathfrak p$-valuation ring. Indeed it dominates the discrete valuation ring $\mathcal O_{E,\mathfrak p}$, whose only larger valuation overring inside $E$ is the field.

All coordinates of $a$ lie in that valuation ring of $\Omega$. The existential statement that the chosen defining equations for $V$ have a solution with $1\mid X_i$ for every $i$ holds over this valued extension of $E$. By the indicated quantifier elimination it holds in $\overline{E_{\mathfrak p}}$ with the extended local valuation. This contradicts badness. This comparison uses the valued structure induced on $E$, so the dominating valuation need not have rank one.

For each bad prime take a generator $c_{\mathfrak p}$ of a positive principal power as in Lemma~\ref{lem:poles}. By \eqref{eq:bad}, $c_{\mathfrak p}$ is a unit of $R[\mathcal O_E]$. Its inverse is algebraic and integral over $R$, hence in $T_R$. Choose a product $c$ of sufficiently high nonnegative powers of these generators so that the earlier fixed algebraic point multiplied by $c$ is integral at all places over the bad primes. This is possible because there are finitely many such places and $c_{\mathfrak p}$ has strictly positive valuation at every place over $\mathfrak p$.

The dilated variety $cV$ is still geometrically irreducible over $E$. At good primes the previously available local integral points remain integral after multiplication by $c\in\mathcal O_E$. At bad primes the fixed scaled algebraic point supplies integral points. Apply Rumely's theorem to obtain a point of $cV$ in $\alg^h$. Dividing by $c$ gives a point of $V$ in $T_R^h$ since $1/c\in T_R$. It satisfies the original integer equations.
\end{proof}

The assertion concerns the existence of a new tuple. Neither an embedding of $R$ into $\bQ$ nor a specialization preserving arbitrary disequations in the original ring is asserted. For tensor catalysis the kernel criterion is exactly what allows the specialization theorem to be used in this form.

\begin{cor}[Reduction to algebraic constants]\label{cor:constants}
For every characteristic-zero domain $R$,
\[
 \Cat(R)=\Cat(T_R).
\]
A successful format over $R$ remains successful over $T_R$. In the converse direction the enlargement bound of Proposition~\ref{prop:descent} applies.
\end{cor}
\begin{proof}
Fix a successful format over $R$ and apply Theorem~\ref{thm:specialize} to the full-column minors in Lemma~\ref{lem:kernel}, as equations in the site maps. Over $T_R$ the resulting maps admit a nonzero auxiliary tensor of that format by the same lemma. In the reverse direction all entries of the maps over $T_R$ are integral over $R$ inside the common ambient field. Proposition~\ref{prop:descent} applies.
\end{proof}

\section{From arbitrary conversions to effective lists}\label{sec:tests}

For a polynomial $f\in\Z[X]$ write $H_f(R)$ if $f$ has a root in $T_R$. The identically zero polynomial can be replaced by $X$ in this definition, and nonzero constants can be omitted from a disjunction. We first prove that all integer tensor pairs give enumerable disjunctions of such predicates. The converse for finite disjunctions already follows from the exact rank theorem.

\begin{prop}\label{prop:list}
Given integer tensors $X,Y$, one can enumerate a list $\mathcal L(X,Y)$ of univariate integer polynomials such that for every characteristic-zero domain $R$,
\[
 X\cp_R Y
 \quad\Longleftrightarrow\quad
 \bigvee_{f\in\mathcal L(X,Y)} H_f(R).
\]
\end{prop}
\begin{proof}
Enumerate witnesses over number fields. Each consists of a finite catalyst format, a common number field $E$, the catalyst entries and the three site maps. One can enumerate number fields by irreducible polynomials over $\Q$, and tuples of their elements in power coordinates. The tensor equations and nonzero condition are finite exact tests. All algebraic witnesses occur up to isomorphism of the number field by the primitive element theorem.

For a witness let $b_1,\ldots,b_h$ be all its entries, including the catalyst. From Lemma~\ref{lem:poles} there is $\beta\in E$ satisfying
\begin{equation}\label{eq:presentation}
 \beta\in\mathcal O_E[b_1,\ldots,b_h],
 \qquad b_i\in\mathcal O_E[\beta]\quad(1\le i\le h).
\end{equation}
One can find such a $\beta$ without an effective bound on the powers used in Lemma~\ref{lem:poles}. Enumerate candidates in $E$ and finite certificates consisting of polynomial expressions in both directions in \eqref{eq:presentation}. Being an algebraic integer is decidable from the rational minimal polynomial, and the identities are decidable in $E$. Search until one certificate succeeds. Equivalently one may compute the finite set of pole ideals and principal powers by ordinary number-field algorithms \cite{Cohen}. Put the cleared minimal polynomial of $\beta$ on the list.

If a witness exists over $R$, Corollary~\ref{cor:constants} supplies a witness with entries in $T_R$. For its number field the enumeration sees a copy with an embedding carrying the entries to these elements of $T_R$. The first part of \eqref{eq:presentation} then puts the corresponding conjugate of $\beta$ in $T_R$, because images of algebraic integers still lie in $\alg$.

Conversely, suppose a listed polynomial has some root in $T_R$. It is conjugate to the enumerated $\beta$. An embedding of $\Q(\beta)$ sending it to this root extends to an embedding of $E$ into $\bQ$. By the second part of \eqref{eq:presentation} all entries of the transported witness belong to $T_R$. The tensor equations are preserved as the end tensors have integer entries, and the transported auxiliary tensor stays nonzero. Apply Corollary~\ref{cor:constants}.
\end{proof}

\begin{prop}[One polynomial]\label{prop:single}
Every predicate $H_f$ can be realized by two binary tensors, uniformly in $f$.
\end{prop}
\begin{proof}
Build the coefficients by an integer circuit and use the noncommutative equation $f(Z)=0$ in one variable. Over $T_R$ Theorem~\ref{main:matching} applies by Lemma~\ref{lem:bezout}. A root in $T_R$ supplies a solution in size one. Conversely a catalytic conversion gives a matrix over $T_R$ satisfying the equation. An eigenvalue of this matrix in $\bQ$ satisfies the polynomial. It is integral over $T_R$ by the monic characteristic polynomial and hence integral over $R$ by transitivity. Thus it belongs to $T_R$. Use Corollary~\ref{cor:constants} to pass between coefficient rings.
\end{proof}

For a finite list one may simply multiply the polynomials, since the coefficient ring is a domain. For an infinite list the input program can produce arbitrarily many polynomials of arbitrarily large degree. The next construction uses the unknown representation dimension to handle unbounded lengths while keeping the tensor format fixed.

\section{A finite system evaluating an unbounded list}\label{sec:evaluate}

Fix an effective enumeration of programs printing univariate integer polynomials. We include lists that are finite or empty. Remove nonzero constants and replace zero polynomials by $X$. Use a computable coding of the remaining finite strings of coefficients in increasing degree order. The code determines both the length and the string, with trailing zeros removed.

\subsection{The coefficient relation}

There is a single integer polynomial
\[
 P(e,k,t,j,c,\mathbf b)
\]
with the following property for signed integers $e,k,t,j,c$. The equation $P=0$ has integer witnesses $\mathbf b$ if and only if $e$ is a nonnegative program index, $t$ codes a polynomial on its modified list, $k$ is the positive length of the code's coefficient string, $0\le j<k$ and its coefficient at position $j$ is $c$. Indeed this relation is computably enumerable. Use the Diophantine representation theorem on nonnegative integer codes. Signed values can be represented by differences of nonnegative variables, the latter by sums of four squares. Require the differences to equal the signed inputs and combine the resulting integer equations by a sum of squares. Only the integer solution property of this polynomial will be used.

Two aspects of the coding matter. First, the same $t$ specifies a unique coefficient at every position of a unique length. Second, different coefficients need not use the same witnesses $\mathbf b$. Their dependence on position will be implemented by separate weight spaces.

\subsection{Forcing integer eigenvalues}

For a matrix $U$ that should have integer eigenvalues, take two new copies of \eqref{eq:sl}--\eqref{eq:cas} and require
\[
 U=Z^+-Z^-.
\]
Require the two signed operators to commute. Across all such constraints require every signed operator to commute with all the other signed operators and with each member of the commutative tuple specified below. No commutation of their auxiliary raising and lowering operators across copies is needed.

\begin{lem}\label{lem:inttest}
On every finite-dimensional solution in characteristic zero all eigenvalues of such a $U$ are integers. Conversely any finite list of integer scalar prescriptions for all such $U$ on a finite family of blocks can be realized with integral auxiliary matrices on blocks of one common positive dimension.
\end{lem}
\begin{proof}
Commuting matrices over an algebraically closed field admit simultaneous upper triangularization by taking a common eigenvector and inducting on the quotient. Hence all eigenvalues are differences of nonzero signed integers by Lemma~\ref{lem:integer}.

For each prescribed integer choose a difference of two nonzero signed integers equal to it. Choose one common dimension divisible by all their absolute values across all blocks and all constraints. Within a block, for each signed integer use repeated copies of the integral model in Lemma~\ref{lem:integer}. The signed matrix is scalar on that block, so all the required commutations hold when the prescribed commutative data are block scalar. The other matrices can use independent decompositions of the same block because no cross commutation of their triples was required.
\end{proof}

The distinction between these constraints and the fully commuting quadruples of Section~\ref{sec:weights} will allow us to choose the weight multiplicities uniformly. In particular, there is no upper bound imposed on the sizes of the integers used in the coefficient code.

\subsection{The equations}

Take one main triple $H,E,F_-$ with signed operator $K$ satisfying \eqref{eq:sl}--\eqref{eq:cas} in place of $Z$. Introduce variables $T,J,C,\mathbf B,X$ and require
\[
 H,K,T,J,C,\mathbf B,X
 \quad\text{to commute pairwise}.
\]
Use the integer constraints of Lemma~\ref{lem:inttest} for $T,J,C,\mathbf B$ with this displayed tuple as the commutative tuple. Impose
\begin{equation}\label{eq:coeff}
 2J=K-I-H,\qquad P(eI,K,T,J,C,\mathbf B)=0.
\end{equation}
Here $e$ is the only scalar parameter. Introduce two further operators $V,Y$. Require that $K,T,X$ commute with each of $E,F_-,V,Y$, and impose
\begin{align}
 [H,V]&=2V,& F_- V F_-&=F_-,& [H,Y]&=0,\label{eq:back}\\
 Y&=C+XVYF_-,&& (I-F_-V)Y=0.\label{eq:horner}
\end{align}
These are a fixed finite set of noncommutative polynomial equations with one central parameter. In particular $C$ is not required to commute with $F_-$. In this section $C$ denotes a coefficient operator, independent of any auxiliary tensor. The purpose of $V$ is to read the next coefficient block back on the current one, and the last equation constrains the value at the beginning of the chain.

\begin{thm}[Evaluation]\label{thm:evaluation}
For every characteristic-zero domain $R$ and program index $e$, the following are equivalent.
\begin{enumerate}
\item The equations just specified have a solution of some positive size over $T_R$.
\item A polynomial on the list of $e$ has a root in $T_R$.
\end{enumerate}
\end{thm}

\begin{proof}
Suppose first that the matrices exist. Work on a vector space over $\bQ$. Take a nonzero joint eigenspace $W$ of $K,T,X$ with eigenvalues $k,t,\beta$. These commute, and each of $E,F_-,H,V,Y,J,C,\mathbf B$ preserves $W$ by the prescribed commutations. In particular $\beta$ lies in $T_R$ by its monic characteristic polynomial and transitivity of integrality. We have $k\in\Z\setminus\{0\}$ and $t\in\Z$ by the two integer lemmas.

On any nonzero $H$-eigenspace in $W$ take a common eigenvector for the commutative tuple. All eigenvalues of $J,C,\mathbf B$ are integers on this space, since they are eigenvalues on the original space. The auxiliary triples used for these integer tests need not preserve $W$. Reading \eqref{eq:coeff} on the common eigenvector forces $k>0$, a valid code $t$ of length $k$ in the list, and a weight
\[
 \lambda_j=k-1-2j,\qquad 0\le j<k.
\]
There is at least one such weight. Put $W_j=\ker(H-\lambda_j I)\cap W$. The preceding argument restricts all eigenvalues of $H$ on $W$ to this list.

On $W_j$ the main square relation and the commutator give
\begin{equation}\label{eq:FE}
 F_-E=j(k-j)I,\qquad
 EF_-=(j+1)(k-1-j)I.
\end{equation}
The first follows by subtracting $(\lambda_j+1)^2$ from $k^2$ and dividing by four. The second follows by adding $\lambda_j$. For $j<k-1$, $F_-$ takes $W_j$ into $W_{j+1}$ and $E$ takes $W_{j+1}$ into $W_j$. Equation \eqref{eq:FE} says that they are inverses up to the same nonzero scalar $(j+1)(k-1-j)$. Consequently every $W_j$ is nonzero and they all have a common dimension $d$. There is no assumption that $H$ is diagonalizable on the entire representation. Only the genuine eigenspaces are being used. The lowering operator kills $W_{k-1}$ by absence of the next weight.

By \eqref{eq:back}, $V$ maps $W_{j+1}$ into $W_j$ and kills $W_0$. Since $F_-$ is injective on $W_j$ for $j<k-1$, the relation $F_-VF_-=F_-$ says that $V$ acts on the next block as the inverse of this isomorphism. The matrix $Y$ preserves the blocks. Thus $(I-F_-V)Y=0$ makes $Y$ zero on $W_0$.

Let $c_j$ be the coefficient at position $j$ of the polynomial coded by $t$. Every eigenvalue of $C$ on $W_j$ is $c_j$. Indeed restrict the other commuting test matrices to a nonzero eigenspace for a given eigenvalue of $C$ there and take a common eigenvector. The integer condition and \eqref{eq:coeff} read the coefficient with this same $k,t,j$, hence the prescribed value. This use of uniqueness does not require $C$ to be a scalar matrix. It implies
\[
 \Tr(C|_{W_j})=d c_j .
\]
Define $y_j=d^{-1}\Tr(Y|_{W_j})$ for $0\le j<k$, and $y_k=0$. On $W_j$ for $j<k-1$, the operator $VYF_-$ is conjugate to $Y$ on the next block. It vanishes on the last block. Taking traces of \eqref{eq:horner} therefore gives
\[
 y_0=0,\qquad y_j=c_j+\beta y_{j+1}\quad(0\le j<k).
\]
Characteristic zero permits division by $d$. Substitution yields $\sum_{j=0}^{k-1}c_j\beta^j=0$, as required.

For the converse choose a listed polynomial and a root $\beta\in T_R$, using the modified list convention. Write $t,k,c_j$ for its code, length and coefficients. Choose integer witnesses $\mathbf b_j$ to \eqref{eq:coeff} at every position. Use the main model of Lemma~\ref{lem:integer} with $K=kI$, repeating it with a common multiplicity $d$. On its block of weight $\lambda_j$ prescribe the scalar values
\[
 T=tI,\quad J=jI,\quad C=c_j I,\quad
 \mathbf B=\mathbf b_j I,\quad X=\beta I .
\]
Choose $d$ by Lemma~\ref{lem:inttest} so all auxiliary integer tests are realized with integral entries and the required commutations. In this model $F_-$ is a shift by one with identity blocks. Let $V$ be the reverse shift killing the initial block. Use the scalar values $y_j$ obtained by the preceding recurrence backwards from $y_k=0$ for $Y$ on each block. These values belong to $T_R$ and $y_0=0$ by the polynomial equation. The relations \eqref{eq:back} and \eqref{eq:horner} now hold on each block. This gives a finite positive-dimensional solution over $T_R$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:lists}]
Proposition~\ref{prop:list} gives the effective list for any pair. Conversely apply Theorem~\ref{main:matching} to the fixed system of Theorem~\ref{thm:evaluation} with the parameter on the source side. Lemma~\ref{lem:bezout} allows the rank theorem over $T_R$. At length one it says precisely that a catalytic conversion over $T_R$ is equivalent to a positive-dimensional solution. Apply Theorem~\ref{thm:evaluation} and Corollary~\ref{cor:constants}. The parameter appears in just one entry by Section~\ref{sec:circuits}, so putting it equal to zero gives the required binary tensor $U$. To obtain a binary pair for a fixed index, replace its parameter variable by a variable built from the unit via an addition circuit, including zero by subtraction.
\end{proof}

\begin{remark}
Although $\beta$ can have arbitrarily high degree over $\Q$, no description of a number field appears in the finite system. The variable $X$ supplies the candidate root and the weight spaces supply an unknown finite coefficient string. The trace allows unrelated nilpotent parts on the different coefficient blocks. Requiring these blocks to be transported copies of a single operator would instead force equal eigenvalues at different positions.
\end{remark}

\section{Inclusion and equality of catalytic theories}\label{sec:galois}

For a characteristic-zero domain $R$ let $\mathcal H(R)$ be the set of integer polynomials having a root in $T_R$. Theorem~\ref{main:lists} and Proposition~\ref{prop:single} already give the equivalence
\begin{equation}\label{eq:comp}
 \Cat(R)\subseteq\Cat(S)
 \quad\Longleftrightarrow\quad
 \mathcal H(R)\subseteq\mathcal H(S).
\end{equation}
The implication to the right needs only binary tensor tests. A priori inclusion on the right permits a different choice of conjugate for each polynomial. We show that a single conjugation suffices for the whole ring.

\begin{lem}[Finite simultaneous conjugation]\label{lem:conjugate}
Suppose $\mathcal H(R)\subseteq\mathcal H(S)$. For every finite subset $A\subseteq T_R$ there is a $\sigma\in\Gal(\bQ/\Q)$ with $\sigma A\subseteq T_S$.
\end{lem}
\begin{proof}
Put $A$ in a number field $E$ and use Lemma~\ref{lem:poles} to obtain $\beta\in T_R$ such that $A\subseteq\mathcal O_E[\beta]$. A cleared minimal polynomial of $\beta$ belongs to $\mathcal H(R)$ and therefore has a root in $T_S$. Choose a Galois automorphism carrying $\beta$ to this root. Since the images of $\mathcal O_E$ are algebraic integers, it works for all of $A$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:galois}]
For $\alpha\in T_R$ consider the subset
\[
 C_\alpha=\{\sigma\in\Gal(\bQ/\Q):\sigma\alpha\in T_S\}.
\]
This set is clopen in the profinite topology. Indeed membership depends only on the restriction to the finite normal closure of $\Q(\alpha)$. By \eqref{eq:comp} and Lemma~\ref{lem:conjugate}, inclusion of the catalytic theories gives the finite intersection property of the $C_\alpha$. Compactness of the absolute Galois group \cite{FJ} supplies a $\sigma$ in every one of these sets. Conversely such a $\sigma$ transports any root of an integer polynomial to a root of the same polynomial. Thus \eqref{eq:comp} gives inclusion of the theories.

If both inclusions hold, choose $\sigma,\tau$ with
\[
 \sigma T_R\subseteq T_S,\qquad \tau T_S\subseteq T_R.
\]
Then $g=\tau\sigma$ satisfies $gT_R\subseteq T_R$. Every element of $T_R$ has finite orbit under $g$ since it is algebraic over $\Q$. Its predecessor on that orbit is also a nonnegative iterate, hence belongs to $T_R$. It follows that $gT_R=T_R$ and therefore $\sigma T_R=T_S$. The converse is immediate.
\end{proof}

\subsection{Examples of the invariant}

\begin{cor}\label{cor:rational}
Suppose $R$ is a characteristic-zero domain with fraction field $F$ and $F\cap\bQ=\Q$. Then
\[
 \Cat(R)=\Cat(R\cap\Q).
\]
\end{cor}
\begin{proof}
Let $\alpha\in T_R$. The monic minimal polynomial over $F$ divides its rational minimal polynomial. The coefficients of the former belong to $F$ and, being symmetric functions of some of the algebraic roots, to $\bQ$. They are therefore rational, so the two monic minimal polynomials agree by irreducibility over $\Q$. Every conjugate root over $F$ is integral over $R$ by transport of a monic equation. The coefficients are consequently rational numbers integral over $R$.

Any rational number integral over a domain containing $\Z$ already belongs to it. Indeed, if $a/b$ is in lowest terms and integral over $R$, a B\'ezout combination of $a/b$ and $1$ gives $1/b$ integral over $R$. Multiplying its degree-$k$ monic equation by $b^{k-1}$ puts $1/b$ in $R$. Apply this observation to the coefficients. They belong to $R\cap\Q$, so $\alpha$ is integral over $R\cap\Q$. The reverse containment of the rings of integral constants is immediate. Apply Theorem~\ref{main:galois}.
\end{proof}

For example $\Z[t]$ in a transcendental indeterminate $t$ has the catalytic theory of $\Z$, as does the subring $\Z[t^2,t^3]$. No normality assumption on the ring is needed.

The example changes when the fraction field contains algebraic constants. Let $E=\Q(\mathrm i)$, $p=5$, $\pi=2+\mathrm i$, and
\[
 R=\Z[\mathrm i,1/\pi].
\]
The two primes above $5$ are distinct. A rational number with a pole at $5$ also has a pole at the prime $(2-\mathrm i)$ and cannot lie in $R$. Rational numbers with other poles are excluded in the same way. Hence $R\cap\Q=\Z$. But $1/\pi$ is a root of $5X^2-4X+1$ and neither root is an algebraic integer, since the norm is $1/5$. Proposition~\ref{prop:single} separates the two catalytic theories by binary tensors.

For subrings of $\Q$ one gets a particularly concise description. Every such unital ring is a localization of $\Z$, by a B\'ezout identity on the numerator and denominator of each element. If the set of inverted primes in one ring is contained in that of another, there is an inclusion of catalytic theories by scalar extension. A missing prime is detected by $pX-1$, again using the rational integrality observation. Thus the inclusion order contains a copy of the full power set order on the rational primes.

\section{Logical complexity of the universal pencil}\label{sec:logic}

The programs of Theorem~\ref{main:lists} specify predicates on domains. This section measures two different problems. One fixes the domain and varies the program. The other compares two programs uniformly over all domains. We use the standard oracle and arithmetical hierarchy conventions of \cite{Soare}.

\subsection{Every relative jump on a localization}

Partition the primes effectively into pairs $(p_{n,0},p_{n,1})$ for $n\in\N$. Given any set $A\subseteq\N$, put
\[
 R_A=\Z[1/p_{n,\mathbf 1_A(n)}:n\in\N].
\]
This ring has membership degree that of $A$ as a subset of the rationals. Indeed factor a denominator and query the finitely many relevant bits. Conversely membership of $1/p_{n,1}$ recovers the bit at $n$.

\begin{thm}\label{thm:jump}
For the fixed pencil of Theorem~\ref{main:lists}, the set
\[
 E_A=\{e:U+eE_a\cp_{R_A} B\}
\]
has Turing degree exactly that of the jump $A'$. The reductions can be chosen uniformly in $A$.
\end{thm}
\begin{proof}
Relative to $A$, enumerate finite formats, rational entries of the maps and catalyst, and retain only entries in $R_A$. The nonzero condition and the tensor equations are decidable in the rationals. Thus $E_A$ is computably enumerable in $A$, giving the upper bound.

For the lower bound take a machine with oracle $A$ and an input. Without the oracle, enumerate all finite halting computations using guessed answers to the queries, insisting on consistency when a query recurs. For each computation list the polynomial
\[
 mX-1,\qquad m=\prod_{(n,b)} p_{n,b},
\]
where the pairs run through the distinct queries with their guessed bits. The empty product is one. The root $1/m$ is integral over $R_A$ if and only if it belongs to $R_A$, by the monic argument above. This is exactly correctness of every guessed bit. Consequently the list test holds precisely when the actual computation halts. The program producing this list can be obtained effectively from the machine and its input. Theorem~\ref{main:lists} gives the reduction.
\end{proof}

Thus the pair $U,B$ stays fixed even as the membership problem for the coefficient ring varies through arbitrary oracle degrees. The lower reduction uses only linear polynomials. The ability to evaluate arbitrary lengths in Section~\ref{sec:evaluate} was needed for the full classification, where pole information may distinguish conjugate algebraic primes.

\subsection{Universal implication and equivalence}

For integer tensor pairs $P=(X,Y)$ and $Q=(X',Y')$, let $P\Rightarrow Q$ mean that $X\cp_R Y$ implies $X'\cp_R Y'$ for every characteristic-zero domain $R$. Write $P\equiv Q$ when implication holds both ways.

\begin{lem}[One-generator tests]\label{lem:onetest}
To test $P\Rightarrow Q$, it suffices to test $Q$ over $\Z[\beta]$ for each algebraic root $\beta$ of each polynomial in the list of Proposition~\ref{prop:list} for $P$. In particular restricting the universal quantifier in the definition to domains with one algebraic generator gives the same implication relation.
\end{lem}
\begin{proof}
For necessity the listed root itself lies in $T_{\Z[\beta]}$, so $P$ holds over this ring. For sufficiency take an arbitrary $R$ satisfying $P$. There is a listed root $\beta\in T_R$. By hypothesis $Q$ holds over $\Z[\beta]$. Extend to $T_R$ by inclusion, and apply Corollary~\ref{cor:constants} to descend to $R$.
\end{proof}

\begin{thm}\label{thm:Pi2}
The relations $\Rightarrow$ and $\equiv$ on integer tensor pairs are $\Pi^0_2$-complete under computable many-one reductions. This holds also for binary pairs of variable format, or for pairs determined by two entries of the single pencil of Theorem~\ref{main:lists}, even with the first input fixed.
\end{thm}
\begin{proof}
By Lemma~\ref{lem:onetest} we have a uniform enumerable sequence of tests. One may enumerate algebraic roots by irreducible factors over the rationals, using one abstract root for each factor since conjugate rings are isomorphic with the integers fixed. Over $\Z[\beta]$ a success is enumerable by specifying all required entries as polynomials in $\beta$ with integer coefficients and testing identities in the number field. Thus every test emitted by any stage must have a successful witness by some later stage. This is a $\Pi^0_2$ condition. Its conjunction with the reverse implication is still $\Pi^0_2$.

For hardness take the first list to consist of $p_n X-1$ for all rational primes $p_n$ in order. For the second list include $p_n X-1$ precisely when a given ordinary program halts on input $n$. The second always implies the first. If some $n$ is missing, $\Z[1/p_n]$ detects that omission, since no reciprocal of another prime is integral there. Thus both implication and equivalence express totality of the given program. Totality is $\Pi^0_2$-complete, as an arbitrary predicate $\forall n\exists s\,D(e,n,s)$ with recursive $D$ is tested by a program searching for the witness on each input. Translate the two lists by Theorem~\ref{main:lists} using either of the stated formats.
\end{proof}

This compares two forms of implication. In Section~\ref{sec:schemes} the universal point of one affine scheme sufficed for ordinary restriction over all rings. Here unrestricted catalysts allow an enumerable disjunction of algebraic tests. The resulting universal family of one-generator rings gives the next quantifier level.

\section{Consequences for localizations and shared catalysts}\label{sec:local}

Over subrings of $\Q$ a useful form of the classification uses only positive information about primes. Write $R_S=\Z[1/p:p\in S]$ for a set $S$ of rational primes, with no effectiveness hypothesis on $S$.

\begin{thm}[Simultaneous tests on all localizations]\label{thm:opens}
The sets of prime sets of the form
\[
 \{S:X\cp_{R_S}Y\}
\]
for pairs of integer tensors are precisely the sets
\begin{equation}\label{eq:opens}
 \{S:(\exists T\in\mathcal U)\ T\subseteq S\}
\end{equation}
for computably enumerable families $\mathcal U$ of finite sets of primes. Every such predicate can be given by one binary tensor pair. A single fixed one-entry pencil realizes all of them by varying the program index.
\end{thm}
\begin{proof}
Enumerate all rational catalytic witnesses for the given integer pair. For each witness record the finite set of primes occurring in denominators of the site maps and auxiliary tensor entries. All such sets are enumerated by finite rational equality tests. A witness works over $R_S$ precisely when its recorded set is contained in $S$. Conversely use the list
\[
 \left(\prod_{p\in T}p\right)X-1,\qquad T\in\mathcal U.
\]
The unique root belongs to $T_{R_S}$ exactly when $T\subseteq S$. Apply Theorem~\ref{main:lists}.
\end{proof}

For a finite collection of localizations a single auxiliary format can accommodate all affirmative tests. More generally, suppose the set of primes one may invert is a fixed finite set $P$. For each minimal affirmative subset $T\subseteq P$ take one working auxiliary tensor over $R_T$. Multiply it by an integer to clear its denominators without changing the maps, which is possible by the homogeneous equation \eqref{eq:kernel}. Take the grouped product of these nonzero integer tensors. Over any affirmative $R_S$ with $S\subseteq P$ one of the chosen tensors works, and the others can be returned by identities. If there are no affirmative subsets the claim is vacuous.

This uniformity can fail for an infinite family even when the tensor pair stays fixed. We give the details since a large description of a catalyst and a large dimension of a catalyst are different obstructions.

\begin{prop}[No bounded shared width]\label{prop:primewidth}
There is a fixed binary pair for which $X\cp_{R_{\{p\}}}Y$ holds on a computably enumerable complete set of primes. On affirmative primes every catalyst over $R_{\{p\}}$ has minimum nonzero matrix rank at least $p$. No total recursive function of $p$ bounds the least successful width on affirmative primes, even allowing positive common powers.
\end{prop}

\begin{proof}
Take an enumerable complete set $\mathcal P$ of primes by indexing primes with an enumerable complete set of natural numbers. Use a polynomial $f(m,\mathbf z)$ with nonzero signed integer witnesses whose projection onto the signed integer $m$ is exactly $\mathcal P$. This is obtained as in Theorem~\ref{thm:nobound}, retaining the condition that $m$ is one of the positive primes. Introduce commuting quadruples for $M,Z_1,\ldots,Z_h$ as in Theorem~\ref{thm:additive} and impose
\[
 f(M,\mathbf Z)=0,\qquad MN=I
\]
with one further matrix $N$. Theorem~\ref{main:matching} gives a fixed binary pair.

For $p\in\mathcal P$ a scalar tuple with $m=p$ gives the tensor product model and one uses $N=p^{-1}I$. Conversely on any successful power the rank theorem gives a matrix solution of size $\rho(C)$ over $R_{\{p\}}$. Apply Lemma~\ref{lem:product} over $\bQ$ to the quadruples. Every successive scalar tuple has first component $m$ a prime of $\mathcal P$. Since $N=M^{-1}$, the rational number $1/m$ is an eigenvalue of $N$ and is integral over $R_{\{p\}}$. It belongs to that ring by the rational integrality argument of Section~\ref{sec:galois}, forcing $m=p$. The dimension of each quotient in the filtration is at least $p$ and at least each absolute witness value. Thus $\rho(C)\ge p$. A recursive width bound would again allow a finite search for all witnesses in the signed integer box, deciding $\mathcal P$.
\end{proof}

For this pair every local ring $\Z_{(q)}$ at a single rational prime $q$ admits a conversion, by choosing any $p\in\mathcal P$ different from $q$. Over $\Z$ no conversion exists, since the inverse of a prime cannot be integral there. This example uses the freedom to choose a different prime and a different auxiliary tensor at each localization. It does not supply a compatible system of local witnesses of the kind studied in \cite{LLseries}.

\subsection{One catalyst for all equal powers}

For arbitrary fixed end tensors over a domain, existence of a catalyst at some positive equal power is equivalent to existence at one copy. Indeed if
\[
 X^{\bo n}\bo C\to_R Y^{\bo n}\bo C
\]
then use the auxiliary tensor
\[
 C\bo\bigoplus_{i=0}^{n-1} X^{\bo i}\bo Y^{\bo(n-1-i)} .
\]
Here the zeroth power is the unit tensor, and one may suppose both end tensors nonzero. Distributing the product over the block sums, all middle terms agree up to permutation and the remaining term uses the given conversion. This is the telescoping argument familiar from multipartite catalysis \cite{Chen}. The converse follows by reuse. If an end tensor is zero the claim follows directly over a domain.

The displayed direct sum can greatly increase the auxiliary dimensions. Theorem~\ref{main:matching} retains the entire spectrum at every equal power of the constructed pair. In particular Proposition~\ref{prop:primewidth} rules out obtaining a small auxiliary space by choosing a large power first. The proof uses the rank of the originally given auxiliary tensor on that power, without incorporating any end tensor into it.

\section{Scope and further questions}

The three levels of comparison in this paper retain different data. A scalar solution may depend on nilpotent parameters, as in Theorem~\ref{thm:scheme}. The rank spectrum over a B\'ezout domain measures finite-dimensional representations at a common size. When auxiliary size is unrestricted, all integer tensor tests on characteristic-zero domains depend only on the ring of integral algebraic constants up to conjugacy.

Three natural questions remain. First, over a general Dedekind domain the saturated image of a matrix may be a nonfree projective module. The compression in Section~\ref{sec:minors} suggests asking for a formula that records its ideal class in addition to rank. Such a formula would have to explain how classes can be shared across matched pairs. Second, the marker in Section~\ref{sec:circuits} lists exponentially many subsets. It is natural to seek a smaller binary marker retaining the two strict bounds needed for different and missing labels, uniformly in the characteristic. Finally, for arbitrary end tensors it would be useful to characterize when the two spectra $\spec_R$ and $\spec_R^*$ agree. Our proof uses a distinguished family of low-rank tests on the end tensors. It gives no general rule for replacing a given auxiliary tensor by an identity of its minimum rank outside this family.

\paragraph{Disclosure.}
The mathematics and text were developed primarily with AI assistance. OpenAI Codex assisted with proof development, drafting, reference searches and manuscript review. No formal proof verification or independent peer review is claimed.

\end{document}